\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Zonotopes with Up to Six Extra Generators Never Exceed the Cube's Isotropic Constant, with Equality Only for Parallelepipeds},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\I}{\mathcal I}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\tr}{tr}

\title[Zonotopes with Up to Six Extra Generators]{Zonotopes with Up to Six Extra Generators Never Exceed the Cube's Isotropic Constant, with Equality Only for Parallelepipeds}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25688163}{December 27, 2026, 13:55 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/BZXTL.TFDXT}{mathpreprints.org/BZXTL.TFDXT}
\end{center}
\vspace{0.3\baselineskip}

\begin{abstract}
For every $n\ge1$, among all full-dimensional linear images of the cube $[-1,1]^{n+6}$ in $\R^n$,
the isotropic constant is maximized precisely by origin-centered parallelepipeds.
More generally, for every dimension $n\ge3$ we prove a stationary-segment reduction for any
origin-symmetric convex body with a segment summand: if the isotropic constant is stationary
in the segment length and deleting that segment leaves at most $6/(n+6)$ of the volume,
then the normalized covariance determinant increases strictly upon quotienting by the segment
direction, unless the body is a prism along that direction.
As a self-contained analytic input in dimension three, we also prove the sharp variance bound
for every real symmetric $2\times2$ quadratic form on a uniform isotropic origin-symmetric
planar convex body, $\Var(Z^\top N Z)\le 2\tr(N^2)-\frac{3}{5}(\tr N)^2$, with equality
for nonzero $N$ precisely for squares whose diagonals lie along an eigenbasis of $N$,
via the sharp directional fourth-moment inequality $\E[(u^\top Z)^2|Z|^2]\le 14/5$.
The proof combines this planar variance theorem and its retained support deficit with a
high-dimensional quadratic variance estimate, a sharp lower-tail comparison for concave
functions, nonlinear ray-wise chord pairing, Hermite interpolation for inverse eigenvalues,
and two auxiliary lifted convex bodies controlling the largest eigenvalue of an inverse
covariance discrepancy in dimension four.
The proof is computer-assisted: four exact integer-coefficient polynomial expansions certify
the planar fourth-moment inequality in Appendix~A, and finitely many exact rational
subdivision checks cover dimensions three through fifty-nine in Sections~6--9; every check
is specified in full so that it can be reproduced from the paper.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/BZXTL.TFDXT}{mathpreprints.org/BZXTL.TFDXT} and \href{https://github.com/david44hello/paper_stationary_segments_zonotopes_slicing/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-27, 13:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25688163}{doi:10.5281/zenodo.25688163} (latest \href{https://doi.org/10.5281/zenodo.25688162}{25688162}) \textperiodcentered{} \href{https://github.com/david44hello/paper_stationary_segments_zonotopes_slicing/tree/v1}{GitHub v1}
\item \textbf{2026-12-27, 15:35 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25690490}{doi:10.5281/zenodo.25690490} \textperiodcentered{} \href{https://github.com/david44hello/paper_stationary_segments_zonotopes_slicing/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_stationary_segments_zonotopes_slicing/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\begin{itemize}
\item We prove the sharp symmetric slicing inequality, with equality cases,
for every zonotope with at most six more generators than its dimension.
\item A stationary segment whose deletion leaves at most $6/(n+6)$ of the volume
gives a strict quotient reduction in every origin-symmetric convex body of
dimension $n\ge3$ that is not a prism. The complementary summand can be any
origin-symmetric compact convex set.
\item We determine the exact maximum variance of every quadratic form
(including indefinite forms) on uniform isotropic origin-symmetric planar
convex bodies, together with its sharp directional fourth-moment inequality
and square rigidity.
\end{itemize}

For a convex body $K$ of dimension $n\ge1$, let $U_K$ be its uniform
probability law, $|K|$ its volume and define its isotropic constant and
normalized covariance determinant by
\[
 L_K=\frac{(\det\Cov U_K)^{1/(2n)}}{|K|^{1/n}},\qquad
 \I(K)=(\sqrt{12}L_K)^{2n}.
\]
In $L_K$ and $\I(K)$ take volume and covariance within the affine hull.
The conjecture $\I(K)\le1$ for all $K=-K$ is stated in \cite[Conjecture~1]{FMS}.
The functional $\I$ is invariant under invertible affine maps, multiplies on products
and equals one on parallelepipeds.

\begin{theorem}\label{th:zono}
Let $n\ge1$. If $K=\sum_{i=1}^m[-a_i,a_i]$ with vectors $a_1,\dots,a_m\in\R^n$
spanning $\R^n$ and $m\le n+6$, then $L_K\le 1/\sqrt{12}$.
Equality holds precisely for parallelepipeds.
\end{theorem}

Repeated and zero generators are allowed. Thus Theorem~\ref{th:zono} also
describes all full-dimensional linear images of $[-1,1]^{n+6}$ in $\R^n$.
Kipp \cite[Proposition~6.1]{Kipp} proved the statement with at most
$n+1$ generators by parallel chord movements. In a companion paper
\cite{Zonotopes2}, a two-generator parallel chord movement gives a finite
reduction for at most $n+2$ generators, establishing a classification of local maximizers in
the generator variables together with determinant couplings, transport
bounds, and random-image, polar, and centroid-body comparisons.
Here we give an independent stationary-segment argument building on the
quadratic variance inequality of \cite[Theorem~1.1]{Variance} and on the
sharp planar quadratic variance theorem proved in Appendix~\ref{app:planar}.
It extends the global isotropic-constant inequality with rigidity through
$n+6$ generators (strengthening the $n+5$ threshold of the first version of
this paper) and establishes the general quotient comparison below for arbitrary
origin-symmetric convex bodies with a segment summand.
Unlike \cite{Zonotopes2}, this argument does not give a finite reduction
by parallel chord movements, a classification of local maximizers in the
generator variables, or determinant transport maps; the general symmetric
slicing conjecture and the even entropy conjecture remain open.

\begin{theorem}\label{th:seg}
Let $n\ge3$. Let $e$ be a unit vector in $\R^n$, $K_b=V+[-be,be]$ with $b>0$
and $V=-V$ compact and convex. Assume $K=K_b$ has interior and
\[
 \frac{d}{db}\I(K_b)=0,\qquad |V|\le \frac{6}{n+6}|K|.
\]
Here $V$ and $e$ are fixed under differentiation, and $|V|$ denotes
ambient $n$-volume, zero for a lower-dimensional summand.
Write $B$ for orthogonal projection onto $e^\perp$.
Then $\I(K)<\I(BK)$ unless $K$ is a prism along $e$,
in which case $\I(K)=\I(BK)$. A prism here means the sum of
a convex body in a hyperplane transverse to $e$ (possibly oblique)
and an interval parallel to $e$.
\end{theorem}

In dimension three, our analysis of the planar quotient $BK$ relies on the
following sharp planar variance theorem and its underlying directional
fourth-moment bound, which we prove independently in Appendix~\ref{app:planar}.
Let $K_0\subset\R^2$ be an origin-symmetric compact convex set with interior,
let $Z$ be uniformly distributed on $K_0$ in the isotropic normalization
$\E[ZZ^\top]=I_2$, and write $|Z|^2$ for the squared Euclidean norm of $Z$.

\begin{theorem}\label{th:planar-var}
For every real symmetric $2\times2$ matrix $N$,
\[
 \Var(Z^\top N Z)\le 2\tr(N^2)-\tfrac{3}{5}(\tr N)^2 .
\]
For $N\ne0$ equality holds precisely when $K_0$ is a square
whose two diagonal directions lie along eigenvectors of $N$.
In particular, $\Var(|Z|^2)\le 8/5$, with equality precisely for squares.
\end{theorem}

\begin{theorem}\label{th:planar-mixed}
For every unit vector $u\in\R^2$,
\[
 \E[(u^\top Z)^2 |Z|^2]\le 14/5 .
\]
If equality holds for one unit vector $u$, then $K_0$ is a square, and
conversely for a square there is equality for every unit vector $u$.
\end{theorem}

The induction for Theorem~\ref{th:zono} starts with a planar chord movement.
In Theorem~\ref{th:seg} the two smallest dimensions require additional
ingredients beyond the general cap and pairing estimates. In dimension three,
Theorem~\ref{th:planar-var} and its retained support deficit sharpen the
variance bound on the projected planar body by estimating the error of
fitting a concave chord-width profile by a quadratic. In dimension four, we
control the largest eigenvalue of an inverse covariance discrepancy by
projecting two different lifts of the three-dimensional base. In both cases
we compare not only the first two moments of chord lengths but also the mass
of very short chords.
The proof is computer-assisted: four exact integer-coefficient polynomial
expansions verify Theorem~\ref{th:planar-mixed} in Appendix~\ref{app:planar},
and finitely many exact rational subdivision checks cover dimensions three
through fifty-nine in Sections~\ref{sec:primary}--\ref{sec:four}; every
check is specified in full so that it can be reproduced from the paper.

\begin{proof}[Proof of Theorem~\ref{th:zono} from Theorem~\ref{th:seg}]
Dimension one is immediate. A maximum exists for fixed list length, allowing
zero entries. By an invertible linear map normalize the generator
matrix to have orthonormal rows. Such matrices form a compact set.
Their cube images contain the unit ball and are uniformly bounded.
Matrix convergence gives Hausdorff convergence, hence convergence of
volumes and moments by dominated convergence off the limiting boundary.
By invariance a maximizer is also maximal among unnormalized lists.

In the plane a sum of $m$ segments has at most $2m$ edges, since
every exposed edge is parallel to a generator. Conversely a symmetric
polygon with $2k$ edges is the sum of $k$ centered segments up to
translation. Take half of each successive edge vector from one half of
its boundary as the half-generators. The Minkowski sum has exactly the
given cyclic edge vectors. At a maximum with more than four vertices
slide a vertex and its opposite with opposite velocities parallel to
the line through the first vertex's neighbors, as in the planar
chord movement argument of \cite[Theorem~2.9]{Meckes}. For small displacements of
either sign the polygon stays convex with the same number of vertices.
Its two triangular caps have a positive area strip between them.
The parallel chords translate without changing length. In transverse
and longitudinal coordinates a uniform point changes from $(X,Y)$ to
$(X,Y+t\beta(X))$. The function $\beta$ vanishes in the middle strip
and is affine and nonconstant on each cap. The covariance determinant is
$\Var(X)\inf_c\E(Y+t\beta(X)-cX)^2$ by the Schur complement. It is a
strictly convex quadratic in $t$, since $\beta(X)$ is not a multiple of
$X$. The area stays fixed, contradicting maximality. Thus only
parallelograms maximize.

Proceed by induction for $n\ge3$. Discard zeros and denote the remaining count by $m$. Deleting the
$i$-th generator leaves the volume fraction $d_i$. The sum of the
$d_i$ is $m-n$, since the volume is $2^n$ times the sum of absolute
$n$-minors and each term survives exactly $m-n$ deletions. This volume
formula follows by adjoining segments and integrating along their
lines, as each increment is the segment length times perpendicular
projection volume. Thus some $d_i\le (m-n)/m\le 6/(n+6)$.
Its length is stationary, and the quotient is generated by at most
$(n-1)+6$ segments. The quotient therefore has $\I\le1$, while
the maximum is at least one. Theorem~\ref{th:seg} forces a prism
over a maximizing quotient. This proves the result by induction.
\end{proof}

\section{Chord lengths and the covariance comparison}

We prove Theorem~\ref{th:seg} in the remainder of the paper.
Stationarity supplies one scalar
identity. Its use will be to control a trace from below. To pass from
the trace to a determinant we will use variance estimates in both
directions, on the original body and on the quotient.

The hypotheses of Theorem~\ref{th:seg} persist under an invertible
linear image. The new length parameter is a positive multiple of
the old one, and projections along the corresponding lines are
linearly isomorphic as quotients. Normalize $\Cov U_K=I$ and put
the segment vertically. Write $h=n-1$ and use $U$ for expectation
on the uniform base $BK$. Over its interior the chords have endpoints
$m(X)\pm r(X)$, where $r\pm m$ are concave, $m$ is odd and $r$ is
even. Boundary values do not affect integration. Set
\[
 \begin{gathered}
 p=Ur,\quad R=r/p,\quad u=p^2/3,\quad s=U(Rm^2),\\
 z=U(R-1)^2,\quad w=U(R-1)^3,\quad W=U(1/R)-1 .
 \end{gathered}
\]
The vertical variance and the volume give
\begin{equation}\label{eq:basic}
 1=s+u(1+3z+w),\qquad |K|=2p|BK|,\qquad
 R\ge b/p=1-|V|/|K|\ge1-D,\quad D=\frac{6}{n+6}.
\end{equation}
If $z=0$, $r$ is constant and $m$ is affine on the base interior,
giving a prism by closure. Assume $z>0$. Write $d=1-D$. The nonnegative concave
function $f=1+(R-1)/D$ has mean one under $U$ and variance $v=z/D^2$.

Set $M=Um^2$, $\rho=R(0)$ and let $C=U(XX^\top)$, $H=C-I_h$, $\ell=\tr H$ and $t=1-u(1+z)$.
Changing $b$ adds a constant to every half-length and leaves the
centers fixed. Differentiate the log determinant of the unnormalized
second moment minus $(n+2)$ times log volume. At identity covariance
stationarity gives $U(|X|^2+m^2+r^2)=n+2$, so
\begin{equation}\label{eq:ell}
 \ell=3t-U m^2,\qquad t-s=u(2z+w)\ge0,\qquad
 \frac{\I(K)}{\I(BK)}=\frac1{u\det(I_h+H)} .
\end{equation}
Here $UR^3\ge UR^2$ by positive correlation. We seek
$\log\det(I_h+H)+\log u>0$.

\subsection*{A quadratic test in the whole body}
Write $Y$ for a uniform point of $K$ with horizontal component $X$.
The horizontal law has density $R$ relative to $U$. Put
\[
 q_n=\frac{(n+1)(n+2)}{(n+3)(n+4)},\quad K_n=5.49q_n,\quad
 \mu_n=1-q_n,\qquad \eta_n=\frac{\mu_n}{K_n-n\mu_n}.
\]
Use the same definitions with $n$ replaced by any dimension at least two.
Direct substitution gives $0<K_n-n\mu_n\le1.5$. In this dimension
abbreviate $\mu=\mu_n$ and $\eta=\eta_n$. For any symmetric
matrix $N$ we have
\begin{equation}\label{eq:var}
 \Var(Y^\top N Y)\le K_n\tr N^2-\mu(\tr N)^2.
\end{equation}
In fact multiply $Y$ by an independent gamma variable of shape $n+1$
and rate one, divided by $\sqrt{(n+1)(n+2)}$. By integration of the
dilates this gives a density proportional to the exponential of a
negative multiple of the gauge of $K$. It is even and log-concave,
with covariance identity. Apply \cite[Theorem~1.1]{Variance}, which
bounds the quadratic variance on that law by $5.49\tr N^2$. The
quadratic first moment stayed fixed and the second was multiplied
by $1/q_n$, proving \eqref{eq:var}.

For $\omega_0=1/R-1$ evaluated at $X$ put $\Delta=\E[\omega_0 YY^\top]$.
Then $\E\omega_0=0$, $\E\omega_0^2=W$, the horizontal block of $\Delta$ is
$H$ and its vertical entry is $U m^2-t=2t-\ell$. Cauchy--Schwarz
against $Y^\top N Y$ with $N=\Delta+\eta(\tr\Delta)I$ gives
\begin{equation}\label{eq:full}
 \tr H^2+(2t-\ell)^2+4\eta t^2\le
 \tr\Delta^2+\eta(\tr\Delta)^2\le K_n W,\qquad
 4t^2\le n(K_n-n\mu)W.
\end{equation}
The last test takes $N=I$. Also $W=U((R-1)^2/R)\le z/(1-D)$.

\subsection*{Conditional variance and a test in the other direction}

Restrict the test matrix $N$ to block diagonal form with vertical
entry $a$. Since $\omega_0$ depends only on $X$, one can pair it with
$\E(Y^\top NY\mid X)$. Thus by variance decomposition
\[
 (\tr N\Delta)^2\le W\left(K_n\tr N^2-\mu(\tr N)^2-\alpha a^2\right),
 \qquad \alpha=\E(4r^4/45+4m^2r^2/3).
\]
Indeed the parenthesis defining $\alpha$ is the variance of the
square of a uniform point of $[m-r,m+r]$ at fixed $X$. In particular,
\begin{equation}\label{eq:trace}
 4t^2\le [n(K_n-n\mu)-\alpha]W,\qquad
 \alpha=\tfrac45 u^2 UR^5+4u U(R^3 m^2).
\end{equation}
For $0\le F\le\alpha$ with $(1+\eta)F<K_n$ put
$\lambda=F/(K_n-(1+\eta)F)$. Then
\begin{equation}\label{eq:cond}
 \tr H^2+(2t-\ell)^2+4\eta t^2+
          \lambda(\ell-2(1+\eta)t)^2\le K_nW .
\end{equation}
Indeed the inverse of the quadratic form before subtraction, acting
on block diagonal matrices with the trace inner product, is
$N\mapsto(N+\eta(\tr N)I)/K_n$. Its value against the unit
vertical projector is $(1+\eta)/K_n$. Subtract $Fa^2$ in the form
and use the rank-one inverse formula, testing with the inverse
applied to the block diagonal part of $\Delta$. This gives
\eqref{eq:cond}. We may weaken $\mu$ first, adjusting $\eta$ accordingly.

On the uniform base put $J=I_h-C^{-1}$ and $j=\tr J$.
Since $U[(1-R) C^{-1/2}XX^\top C^{-1/2}]=J$,
the same variance test in dimension $h$ gives
\begin{equation}\label{eq:reverse}
 \tr J^2+\eta_h j^2\le K_h z,\qquad
 \log\det C\ge \ell-\tfrac16\tr H^2-\tfrac13(\ell-j).
\end{equation}
For the second inequality apply
$a-\log(1+a)\le a^2/6+a^2/(3(1+a))$ for $a>-1$ to the eigenvalues
of $H$, using $\tr(HJ)=\ell-j$. The right side minus the left
vanishes at zero with derivative $a^3/(3(1+a)^2)$.

\section{A comparison for chord lengths}\label{sec:cap}

The survival $S(a)=U\{f\ge a\}$ has concave $h$-th root on its
support by Brunn--Minkowski. In particular it is log-concave.
Compare to $(1-a/(h+1))_+^h$ for $a\ge0$. Both start at one with
integral one. The support of $S$ cannot extend farther, by comparison
of the root with the chord from zero to the far endpoint. The
difference of survivals has signs first plus then minus by concavity
against the affine root. Integration against $2a$ gives
\[
 0<v\le h/(h+2).
\]
Also $Uf^3\le6$ by integrating
$S(a+b+c)\le S(a)S(b)S(c)$ over the positive octant, using
log-concavity and $S(0)=1$.

For $0<c\le1$ let $Z_h$ have survival $(1-a)_+^h$ on the positive
axis, and define
\[
 P_c=\int_0^1(1-ca)^h\,da,\quad m_c=cP_c=\frac{1-(1-c)^{h+1}}{h+1},
 \quad Z_c^*=\frac{\min(Z_h,c)}{m_c},\quad R_c=d+DZ_c^* .
\]
Use the limit $Z_0^*=1$ and put $F_i=F_i(c)=\E R_c^i$,
$v(c)=\Var Z_c^*$. These are scalar model quantities. For $i\ge1$,
\[
 \E (Z_c^*)^i=\frac i{P_c^i}\int_0^1 a^{i-1}(1-ca)^h\,da .
\]
In particular $\E Z_c^*=1$. As $c$ increases, $m_c$ increases and
$P_c$ decreases. The survival $(1-m_ca)^h$ up to $1/P_c$ decreases
on the common range while its upper endpoint increases. Thus the
difference of survivals for the larger minus the smaller parameter
has signs minus, plus. By the equal means, expectations of convex
functions increase, as is seen by subtracting a constant from the
derivative at the crossing before integrating against the difference.
This applies to $F_2,F_3,F_5,F_{-1}$ and to $F_3-F_2$ since $d\ge1/3$.

Choose $c$ by $v(c)=v$, possible by continuity from $0$ to $h/(h+2)$.
Up to $1/P_c$ compare $S^{1/h}$ to $1-m_ca$, stopping the former
at the end of its support. By concavity and agreement at zero,
$S$ minus the model survival has signs plus, minus up to the cutoff,
and is nonnegative thereafter. The integrals against one and the
identity vanish. Hence unless the laws agree all three signs occur.
This gives the peak bound in
\begin{equation}\label{eq:capmatch}
 f(0)\ge 1/P_c,\qquad U\phi(R)\ge\E\phi(R_c)
 \quad\text{for convex }\phi'\text{ on }[d,\infty).
\end{equation}
For the second assertion integrate against the survival difference
after subtracting from the derivative of $\phi(d+Da)$ its secant
through the two sign changes. For concave derivative the inequality
reverses. In particular $W\le F_{-1}-1$.

For numerical use put $Q=1+dm_c/D$. Polynomial division when
integrating $a^{h-1}/(Q-a)$ from $1-c$ to one, and the atom at
the cutoff, give
\begin{align}
 F_{-1}-1&=\frac{hm_c}{D}
 \left[Q^{h-1}\log(1+D/(dP_c))
 -\sum_{i=1}^{h-1}Q^{h-1-i}\frac{1-(1-c)^i}{i}\right]\nonumber\\
 &\quad +(1-c)^hP_c/(D+dP_c)-1 .\label{eq:inverse}
\end{align}
Write $W_{12}(c)$ for the right side with logarithm replaced by
\begin{equation}\label{eq:atanh}
 2\sum_{i=0}^{11}\frac{r_*^{2i+1}}{2i+1}
 +\frac{2r_*^{25}}{25(1-r_*^2)},\qquad
 r_*=\frac{D}{D+2dP_c}.
\end{equation}
This upper bound follows by the hyperbolic arctangent series.

\begin{lemma}\label{lem:tail}
For the matched parameter, $hm_c\le3v$, and $m_c/v(c)$ is
nonincreasing on $0<c\le1$. We have the sharp bound
\[
 U\{f\le r\}\le 1-(1-m_cr)^h\qquad(0\le r\le1/3).
\]
\end{lemma}
\begin{proof}
Write $V(m_c)=v(c)$ and $\psi(s)=1-(1-(h+1)s)^{1/(h+1)}$,
the inverse to $c\mapsto m_c$. By survival integration and substitution,
\[
 1+V(m_c)=\frac2{m_c^2}\int_0^c y(1-y)^h\,dy
          =\frac2{m_c^2}\int_0^{m_c}\psi(s)\,ds .
\]
The series for $\psi$ begins with $s+hs^2/2$ and has positive
coefficients thereafter. Hence $V$ increases strictly and $V(m)/m$
increases from $h/3$, including the far endpoint by continuity.

Take $0<r\le1/3$ with $S(r)<1$ and a supporting line $1-t_0(x-a)$
to $S^{1/h}$ at $r$. We have $t_0>0$ and $0\le a<r$. Therefore
$f$ is stochastically dominated by $a+Z_h/t_0$. In particular
$m'=t_0(1-a)\le \E Z_h$. Cap this upper envelope at a single
endpoint to make its mean one, obtaining
$a+\min(Z_h,\psi(m'))/t_0$. Its second moment is at most that
of $f$, since the survival difference (actual minus capped) is
nonpositive before that endpoint and nonnegative afterwards,
with integral zero. Thus
\[
 v\ge(1-a)^2 V(m')\ge V(t_0(1-a)^3).
\]
As $(1-a)^3\ge1-3a\ge(r-a)/r$, we get $m_cr\ge t_0(r-a)$.
Use equality at the point of contact. There are no atoms below one
by continuity of the root on the interior and positivity of $f$
in the base interior, which also settles $r=0$ and $S(r)=1$.
The matched cap itself attains equality, for example by taking
$Z_h=1-|X|$ on a uniform Euclidean unit ball.
\end{proof}

Consequently any nonnegative nonincreasing cost supported on
$[0,1/3]$ can be integrated against $hm_c(1-m_ca)^{h-1}\,da$
for an upper bound, by layer integration. For a different estimate
on the longer interval $[0,1]$, apply \eqref{eq:capmatch}
to $(1-R)_+^3$, whose derivative is concave. The cap has density
at most $hm_c$ in the $f$ variable up to one. Therefore
\begin{equation}\label{eq:near}
 U(1-R)_+^3\le 3Dz/4,\quad w\ge-3Dz/4,\quad
 W/z\le1+3D/(4d).
\end{equation}
Here $W=z+U[(1-R)^3/R]$.

\section{Dimensions sixty and above}

Suppose $n\ge60$ and $\det C\le1/u$. Then $D\le d_0=.091$,
$q_n\le1-2D/3$ by substitution. By \eqref{eq:full},
\eqref{eq:reverse} and $\ell-j=\tr(HJ)$,
\begin{align*}
 \ell+\log u &\le K_nW/6+\sqrt{K_nWK_hz}/3
 \le K_n(z/6+W/3)\\
 &\le 5.49(1-2D/3)(1/2+D/(4d))z\le2.745z .
\end{align*}
On the other hand $s\le t\le\sqrt{13.5/(n+6)}<.46$ by
\eqref{eq:full}, $W\le z/d$ and $z\le D^2$. Put
$A=3(2z+w)/(1+3z+w)$. Then $0\le A\le6D^2(1+D)$ since
$2z+w=(2-3D)z+D^3(Uf^3-1)$ and $Uf^3\le6$.
By \eqref{eq:basic}--\eqref{eq:ell} and $M\le s/d$,
\[
 \ell+\log u\ge A-\log(1+3z+w)+(3-1/d-A)s+\log(1-s).
\]
The last two terms sum to at least zero, since $3-1/d-A>1.8$
and $1.8\cdot.46>-\log(.54)$, followed by concavity in $s$.
The first difference increases with $w$ since its derivative has
numerator $2-w$ and $w\le 5D^3$. Substitute $w_0=-3Dz/4$,
write $x_0=3z+w_0$ and use
$\log(1+x_0)\le x_0-x_0^2/(2(1+x_0))$ to get
\[
 A-\log(1+3z+w)\ge
 \frac{3z+2w_0-x_0^2/2}{1+x_0}
 \ge z\frac{3-1.5d_0-4.5d_0^2}{1+3d_0^2}>2.745z .
\]
This proves the strict comparison in these dimensions.

\section{Matching chords on a ray}\label{sec:radial}

In low dimensions $s/d$ may be too large an upper bound for $U m^2$.
To compare $U m^2$ with $s/b_*$ at a threshold $b_*>d$, pair a short
chord with a longer one on the same ray. We give the argument including a possible unpaired outer tail.

On each ray from the origin $R$ is concave and nonincreasing, with
$R(0)\ge1$. Match each outer radius $X_1$ with $R(X_1)=b_*-a<b_*$
to the inner radius $X_2$ with $R(X_2)=b_*+g(a)$.
Here $g$ is smooth and strictly increasing on its open domain with
continuous endpoint limits, starting from zero, and $0<g(a)<B_0\le R(0)-b_*$.
Below the maximum the levels on the ray are unique. By concavity
$|dX_2/dX_1|\ge g'(a)$ almost everywhere since the absolute slope
on the outer interval dominates that on the inner interval.
One may make this substitution on compact interior subintervals
and exhaust the open ranges, since there the radial function and its
inverse are locally Lipschitz. The minimum allowed level $d$ is
unattained in the interior by concavity and $R(0)\ge1$.

Set $\rho_*=X_2/X_1$ and $\sigma=(B_0-g(a))/(B_0+a)$.
Concavity of $R$ and $R\pm m/p$ between $0$ and $X_1$ gives
\begin{equation}\label{eq:pair}
 0<\sigma\le\rho_*<1,\qquad
 |m(X_1)-m(X_2)/\rho_*|\le p(B_0+a)(1-\sigma/\rho_*).
\end{equation}
Indeed replacing $R(0)-b_*$ by $B_0$ only enlarges this last
upper bound. Against the outer radial weight $X_1^{n-2}dX_1$ the
paired contribution to $b_* U m^2-s$ is bounded above by
\[
 a\left[m(X_1)^2-J_*\big(m(X_2)/\rho_*\big)^2\right],
 \qquad J_*=\frac{g(a)}a g'(a)\rho_*^n .
\]
Unpaired inner points contribute nonpositively. When $J_*>1$,
completing the square bounds the display by
\begin{equation}\label{eq:paircost}
 p^2 a(B_0+a)^2\frac{(1-\sigma/\rho_*)^2}{1-1/J_*}.
\end{equation}
In our uses $J_*=1$ can occur only at $\rho_*=\sigma$, where
the paired contribution is nonpositive by \eqref{eq:pair}.

Take $e>0$ with $B_0=(n+1)e\le\rho-b_*$. On $0<a<e$ choose
the matching by
\[
 \int_0^{g(a)} y(B_0-y)^n\,dy=\int_0^a y(B_0+y)^n\,dy .
\]
The function $B_0r^{n+1}/(n+1)-r^{n+2}/(n+2)$ takes equal
values at $B_0-g(a)$ and $B_0+a$. It is zero at $0$ and
$B_0+e$, increasing up to $B_0$ and decreasing thereafter.
Hence $g$ is smooth and strictly increasing on the open interval $(0,e)$
with continuous endpoint limits $g(0^+)=0$ and $g(e^-)=B_0$, and
$J_*=(\rho_*/\sigma)^n$ on $(0,e)$ by differentiation. Write
$S_k(\sigma)=\sum_{i=0}^k\sigma^i$. By \eqref{eq:paircost},
since $(1-r)/S_{n-1}(r)$ decreases and $\sigma/\rho_*\ge\sigma$,
the paired contribution is at most $p^2e^3\Phi_n(q)$ where
\begin{equation}\label{eq:nonlinear}
 q=\frac ae=1-\frac{(n+2)\sigma^{n+1}}{S_{n+1}(\sigma)},\qquad
 \Phi_n(q)=q(n+1+q)^2\frac{1-\sigma}{S_{n-1}(\sigma)} .
\end{equation}
The first identity follows from the equal values of the primitive.
As $\sigma$ goes from zero to one, $q$ decreases from one to zero.
In particular $\Phi_n$ increases in $q$.

For full pairing take $b_*=d+D\delta$, $e=D\delta$, with
$0<\delta\le\min(1/3,f(0)/(n+2))$. Since $q=1-f/\delta$ on
the paired outer range, Lemma~\ref{lem:tail} gives
\begin{equation}\label{eq:pairdone}
 M\le s/b_*+\epsilon u z,\qquad
 \epsilon=\frac{9D\delta^4}{b_*}\frac{hm_c}{3v}\,I_n,\quad
 I_n\ge\int_0^1\Phi_n(q)\,dq .
\end{equation}
Indeed integrating against $hm_c\,df$ costs at most
$3uD^3\delta^4hm_c I_n$. When $e<b_*-d$ we bound the unpaired
outer range separately in Section~\ref{sec:three}.

\section{A common test in dimensions four through fifty-nine}\label{sec:primary}

Set $x=\sqrt z>0$, $y=(1-u)/x$, so $u=1-xy$ and
$T=2(y-ux)=2t/x\ge0$. By \eqref{eq:full},
$T^2\le1.5n/(1-D)=1.5(n+6)$, whence $0\le y\le12$.
Use the matched cap of Section~\ref{sec:cap} and the full pairing
of Section~\ref{sec:radial}. Choose $a>0$ with $UR^3\ge1+az$.
As $s\le1-u(1+az)$, equations \eqref{eq:ell} and
\eqref{eq:pairdone} imply
\begin{align}
 y/x&\ge a/(1+a x^2),&
 \Lambda:=\ell/x&\ge L:=\beta y+ux\,e_*,\nonumber\\
 \beta&=3-1/b_*,& e_*&=a/b_*-3-\epsilon .
 \label{eq:L}
\end{align}
We use choices with $\beta\ge1$, $e_*>0$ and $b_*^2\le2d^2$.

The same pairing improves the conditional variance. The tangent
$R^3\ge3b_*^2R-2b_*^3$ gives
$U(R^3m^2)\ge b_*^2s-2b_*^3\epsilon u z$.
Substitute $s=1-uUR^3$ in \eqref{eq:trace}. The third derivative
of $.8R^5-4b_*^2R^3$ is $48R^2-24b_*^2\ge0$ on $[d,\infty)$.
Thus \eqref{eq:capmatch} applied to this combination yields
\begin{equation}\label{eq:floor}
 \alpha\ge4u b_*^2+u^2\left[.8\E R_c^5-4b_*^2\E R_c^3
                                   -8b_*^3\epsilon z\right].
\end{equation}

\subsection*{A determinant test using centered eigenvalues}

Use $F$ and $\lambda$ as in \eqref{eq:cond}. Take $V\ge K_nW/z$.
By that inequality
\[
 \tr H^2/z+\eta T^2+(\Lambda-T)^2+
          \lambda(\Lambda-(1+\eta)T)^2\le V .
\]
Put $A=1+\lambda+1/h$, $B_1=1+\lambda(1+\eta)$.
Completing squares and minimizing over $\Lambda\ge L$ gives
\begin{align}
 \tr H^2/z&\le M_*:=V-
  \left(\eta+\frac{\lambda\eta^2}{1+\lambda}\right)T^2
  -(1+\lambda)(L-B_1T/(1+\lambda))_+^2,\nonumber\\
 \tr[(H-(\ell/h)I_h)^2]/z&\le S_*:=V-
 \left(\eta+\frac{1+\eta}{h}\right)\frac{B_1}{A}T^2
 -A(L-B_1 T/A)_+^2 .
 \label{eq:scatter}
\end{align}
The second bound includes $\Lambda^2/h$ in the minimized cost.
By \eqref{eq:reverse} and $\ell-j=\tr(HJ)$,
$j/x\ge L-x\sqrt{M_* K_h}$. Hence
\[
 \tr[(J-(j/h)I_h)^2]/z\le
 N_*:=K_h-(\eta_h+1/h)(L-x\sqrt{M_* K_h})_+^2.
\]
Negative bounds exclude a point. Pair the two traceless parts to get
\[
 (\ell-j)(1+\ell/h)\le\ell^2/h+z\sqrt{S_* N_*}.
\]
Insert this in \eqref{eq:reverse} and then use $\ell\ge xL$.
Indeed $v_1-v_1^2/(3(h+v_1))$ increases for $v_1\ge0$, and the
negative term with $\sqrt{S_* N_*}$ increases as well.

For $0\le r<1$ write
$C_0(r)=\sum_{i=0}^6 r^i/(i+2)+r^7/(9(1-r))$.
Since $-\log u\le xy+x^2y^2 C_0(xy)$, the desired
$\log\det C+\log u>0$ follows if
\begin{equation}\label{eq:sufficient}
 (\beta-1)y/x+u e_*-y^2 C_0(xy)>
 \frac{M_*}6+\frac{L^2/h+\sqrt{S_*N_*}}{3(1+xL/h)} .
\end{equation}

\subsection*{Two bounds from inverse eigenvalues}

Denote the left hand side of \eqref{eq:sufficient} by $G_*$.
Suppose $\det C\le1/u$. Then
\[
 G_*\le (xL+\log u)/z\le (\ell-\log\det C)/z,\qquad
 \tr J^2/z\le N_0:=K_h-\eta_h(L-x\sqrt{M_*K_h})_+^2 .
\]
For an eigenvalue $p_1$ of $H$ we have $-1<p_1\le r_1=x\sqrt{M_*}$.
Integrating $t_1/(1+t_1)$ between zero and $p_1$ gives
\[
 p_1-\log(1+p_1)\le
 \left(\frac{p_1}{1+p_1}\right)^2(1+r_1)(1/2+r_1/6).
\]
For $p_1\le0$ bound $1+t_1$ below by $1+p_1$.
For $p_1\ge0$ use $\log(1+p_1)\ge p_1-p_1^2/2+p_1^3/(3(1+p_1))$
from the integral remainder. Summing gives the first bound
\begin{equation}\label{eq:invcost}
 G_*\le N_0(1+r_1)(1/2+r_1/6).
\end{equation}

To sharpen this estimate when the eigenvalues are small we use
a fourth moment bound. Every eigenvalue $q$ of $J$ satisfies
\begin{equation}\label{eq:fourth}
 |q|\le x\sqrt{6(h+1)(h+2)/((h+3)(h+4))-1}.
\end{equation}
Indeed $q=U[(1-R)(Z^2-1)]$ for a variance-one linear coordinate $Z$
of the uniform base. The density of $|Z|$ has concave $(h-1)$-st
root on its support $[0,T_0]$. Its ratio to $(1-y/T_0)^{h-1}$
is nondecreasing by the chord inequality. Hence the second moment
is at least $2T_0^2/((h+1)(h+2))$ by comparison with this density
after normalization. Thus $T_0\le T_*=\sqrt{(h+1)(h+2)/2}$.
Compare instead with $h(1-y/T_*)_+^{h-1}/T_*$, with second moment
one. By concavity against an affine root, the density difference
has signs minus, plus, minus, allowing empty intervals. Equal mass
and second moments force all signs unless the densities agree.
Multiply by $(y^2-a^2)(y^2-b^2)$ for the two crossings $a,b$ to
bound $UZ^4$ by the comparison fourth moment
$6(h+1)(h+2)/((h+3)(h+4))$. Apply Cauchy--Schwarz.

Take $0<r<1$ bounding $|q|$ and write $a_0=r/h$.
For $0\le b_0\le(2+r)(1-r)^2/(6(1+r))$, put
\[
 F(q)=\frac q{1-q}+\log(1-q)-b_0\left(\frac q{1-q}\right)^2.
\]
Then $F'''(q)=[2(2+q)(1-q)-12b_0(1+q)]/(1-q)^5\ge0$ on
$[-r,r]$, since $(2+q)/(1+q)$ and $1-q$ decrease there.
The quadratic interpolating $F$ at $r$ and doubly at $-a_0$ is a
majorant by the sign of the remainder $(q+a_0)^2(q-r)F'''(\xi)/6$.
In particular if
\[
 A_0\ge\frac{F(r)-F(-a_0)}{(r+a_0)^2}-\frac{F'(-a_0)}{r+a_0},
 \quad B_0=F'(-a_0)+2a_0 A_0,\quad
 C_*\ge h[F(-a_0)+a_0F'(-a_0)+a_0^2A_0],
\]
then $\sum F(q)\le A_0\tr J^2+B_0 j+C_*$. Integration gives
$-\log(1-q)\ge q+q^2/(2(1+r))$. Summing and using the assumed
determinant bound yields $j\le-\log u-\tr J^2/(2(1+r))$.
For $B_0\ge0$ our second necessary inequality is therefore
\begin{equation}\label{eq:hermite}
 G_*\le b_0 M_*+
   \left(A_0-\frac{B_0}{2(1+r)}\right)_+ N_0
   +B_0\frac{-\log u}{z}+\frac{C_*}{z}.
\end{equation}

\subsection*{A direct product test when \texorpdfstring{$n=4$}{n=4}}

Here $h=3$. For $g=1+xL/3>x\sqrt{2S_*/3}$,
\begin{align}
 (u\det C-1)/z\ \ge{}&
 (\beta-1)y/x+u e_*-yL\nonumber\\
 &+u\left[L^2/3+xL^3/27-gS_*/2-xS_*\sqrt{S_*/6}/3\right].
 \label{eq:product}
\end{align}
Subtract their common mean from the three eigenvalues of $C$.
The remainders sum to zero and have squared norm $b\le zS_*$.
Each is at least $-\sqrt{2b/3}$ by Cauchy--Schwarz, so we can
reduce the common mean to $g$ while retaining positivity.
Their pairwise products sum to $-b/2$ and their product is at least
$-b\sqrt{b/6}/3$, by nonnegativity of the cubic discriminant
$b^3/2-27(\text{product})^2$. Expand the resulting lower bound
for the product after adding $g$ back.

\subsection*{Rational verification on the cap and the scale}

Every finite decimal below is exact. Use the following steps on a closed rectangle
$[c_-,c_+]\times[l,m]$ in $(c,y)$, starting at $[0,1]\times[0,12]$.
An accepted rectangle may be infeasible. Use exact rational arithmetic,
rounding only where specified. Define
$\operatorname{up}(a)=(1+\lfloor\sqrt{\lfloor10^{16}a\rfloor}\rfloor)/10^8$.

\begin{enumerate}
\item At $c_-$ round $1/P_c,v(c),F_3,F_5$ down to
multiples of $10^{-10}$ to obtain $p_*,v_-,F_{3,-},F_{5,-}$.
At $c_+$ round $v(c),F_3,W_{12}(c)$ up to multiples of
$10^{-10}$ to get $v_+,F_{3,+},W_+$. These bound the corresponding
moments by the monotonicity proved in Section~\ref{sec:cap}, with
$W_+$ bounding $W$. Put
\[
 x_-=D(\operatorname{up}(v_-)-10^{-8}),\quad
 x_+=D\operatorname{up}(v_+),\quad
 a=\max\left(3-3D/4,\frac{F_{3,-}-1}{x_+^2}\right).
\]
This $a$ works on the whole box by \eqref{eq:near} and
\eqref{eq:capmatch}. Set $f_*=a/(1+a x_+^2)$.
Accept if $x_- l\ge1$ or $m<x_- f_*$. Otherwise use
\[
 l'=\max(l,x_- f_*),\quad u_-=(1-x_+m)_+,\quad u_+=1-x_-l'.
\]

\item Take $\delta=\min(11/40,p_* /(n+2))$. In \eqref{eq:pairdone}
use the lesser of one and $hm_{c_-}/(3v_-)$ rounded up to a multiple
of $10^{-10}$ in place of $hm_c/(3v)$, using one if $v_-=0$.
This works by Lemma~\ref{lem:tail}. For $I_n$ divide the unit
$\sigma$ interval in \eqref{eq:nonlinear} into 256 equal parts.
Multiply $\Phi_n$ at the smaller $\sigma$ by the decrease in $q$
on each part. Round each product up to a multiple of $10^{-10}$ and
sum. Form $b_*,\epsilon,\beta,e_*$ by \eqref{eq:pairdone} and
\eqref{eq:L} using the same $a$ throughout.
Check $\beta\ge1$, $e_*>0$ and $b_*^2\le2d^2$. Use
\begin{align*}
 L_-&=\beta l'+u_- x_- e_*, &L_+&=\beta m+u_+ x_+ e_*,\\
 T_-&=2(l'-u_+ x_+)_+, &T_+&=2(m-u_-x_-).
\end{align*}
Accept if $T_+<T_-$.

\item In \eqref{eq:floor} use $F_{5,-},F_{3,+},x_+^2$ for
the two moments and $z$. Take the minimum over $u_-,u_+$, clipping
the answer to $[0,1.5]$ to define $F$, since the quadratic is
concave or increasing on the nonnegative axis. Check $(1+\eta)F<K_n$
and compute $\lambda$. Take $V=K_n(1+3D/(4d))$ by \eqref{eq:near}.
When $x_->0$ decrease this to $\min(V,K_n W_+/x_-^2)$.

\item In \eqref{eq:scatter} bound $M_*,S_*$ above by $M_+,S_+$
using $T_-$ in the direct squares and $L_-,T_+$ inside the
positive parts. Accept if either is negative. If $u_-=0$ the
primary test now ends without acceptance. Otherwise set
\[
 D_*=(L_--x_+\operatorname{up}(M_+K_h))_+^2,\quad
 N_+=K_h-(\eta_h+1/h)D_*,\qquad N_{0,+}=K_h-\eta_h D_*.
\]
Accept if $N_+<0$. For the remaining tests use
$Y_0=\max(f_*,l'/x_+)$ as a lower bound on $y/x$ and
\[
 G_-=(\beta-1)Y_0+u_-e_*-m^2 C_0(x_+m)\le G_* .
\]
For \eqref{eq:sufficient} and \eqref{eq:invcost} accept if
$G_-$ exceeds either of
\[
 \frac{M_+}6+\frac{L_+^2/h+\operatorname{up}(S_+N_+)}{3(1+x_- L_-/h)},
 \qquad N_{0,+}(1+r_1)(1/2+r_1/6),\qquad r_1=x_+\operatorname{up}(M_+).
\]

\item For \eqref{eq:hermite} take the bound in \eqref{eq:fourth}
using $x_+$ and $\operatorname{up}$, rounding the resulting
product up to a multiple of $10^{-10}$ for $r$. Skip this step
if $r\ge.6$ or $x_-=0$. Try both endpoints of the range of $b_0$.
For $A_0$ use its displayed lower limit with an upper bound on
$F(r)$ and a lower bound on $F(-a_0)$. For $C_*$ use the displayed
limit with an upper bound on $F(-a_0)$. For these bounds truncate
$\log(1-r)$ after degree ten and $\log(1+a_0)$ after degrees eight
and seven for lower and upper respectively. Compute $F'(-a_0)$
exactly. If $B_0,C_*\ge0$, accept if $G_-$ exceeds the right
side of \eqref{eq:hermite} with $M_+,N_{0,+}$, $C_*/x_-^2$
and the bound $-\log u/z\le m/x_-+m^2 C_0(x_+m)$.

\item In dimension four only, if $1+x_-L_-/3>x_+\operatorname{up}(2S_+/3)$,
apply \eqref{eq:product}. Bound its first line below by
$(\beta-1)Y_0+u_- e_*-m L_+$. In the bracket use $L_-,x_-$ in the
positive terms and $L_+,x_+,S_+$ and $\operatorname{up}$ in
the subtractions. Multiply the resulting bracket by each endpoint
of $u$, keeping the lesser value. Accept if the resulting sum
is strictly positive.
\end{enumerate}

For $n=4$ also try Section~\ref{sec:four} on unaccepted rectangles.
For each $n$ bisect every remaining rectangle along $c$ if
$2(c_+-c_-)\ge m-l$, otherwise along $y$, testing both children.
Start at depth zero and fail for any unaccepted rectangle at depth
42. For $5\le n\le59$ the primary test alone accepts every terminal
rectangle, reaching attained outer depth at most 30. The counts in ascending order of $n$ follow.
\[
\begin{array}{c|rrrrrrrrrrr}
5\text{--}15&31881&16117&13607&11434&9415&7813&6385&5322&4359&3555&2836\\
16\text{--}26&2078&1645&1289&1006&816&601&441&344&263&222&185\\
27\text{--}37&143&122&114&95&81&74&65&57&53&45&43\\
38\text{--}48&38&33&30&30&24&22&20&18&18&16&14\\
49\text{--}59&14&14&14&13&13&13&10&10&10&10&10
\end{array}
\]
This proves Theorem~\ref{th:seg} for $n\ge5$.

\section{Dimension three}\label{sec:three}

Here $h=2$, $D=2/3$, $d=1/3$ and $P_c=1-c+c^2/3$.
Assume for contradiction that $P_*=\det C\le 1/u$. We will use
the full covariance test and a sharper estimate in the reverse
direction. For the latter, even the sharp planar variance bound
leaves room for improvement because the chord width is concave.

\subsection*{Two bounds on the chord midpoints}

We give two choices of $b_*,E$ for which
\begin{equation}\label{eq:threemid}
 M\le (s+uE)/b_* .
\end{equation}
The first adapts to the lower bound for the peak. Use
\begin{equation}\label{eq:threefull}
 0<\delta\le\min(1/3,1/(5P_c)),\qquad
 b_*=d+D\delta,\qquad E=6m_cD^3\delta^4\cdot2.64 .
\end{equation}
Indeed $\rho\ge b_*+4D\delta$. Recall the nonlinear pairing on
rays. With $e>0$ and $\rho\ge b_*+4e$ its bound for the contribution
to $b_* M-s$ at $0<a=b_*-R<e$ is $p^2e^3 G(a/e)$, where
\[
 G(v_1)=v_1(4+v_1)^2\frac{1-\sigma}{1+\sigma+\sigma^2},
 \qquad
 v_1=1-\frac{5\sigma^4}{1+\sigma+\sigma^2+\sigma^3+\sigma^4}.
\]
This increases in $v_1$, and $\int_0^1G(v_1)\,dv_1<2.64$.
For this last check split $[0,1]$ in $\sigma$ into 1024 equal
intervals. Multiply $G$ at each left endpoint by the decrease in
$v_1$ on the interval. Rounding each product up to a multiple of
$10^{-11}$ and adding gives $263617415207/10^{11}$.
For \eqref{eq:threefull} take $e=D\delta$. The entire outer range
is paired, and the lower-tail estimate on $f$ allows integration
against $2m_c\,df$ on $0\le f\le\delta$. Use $p^2=3u$ to obtain
\eqref{eq:threemid}.

The second choice is
\begin{equation}\label{eq:threehalf}
                   b_*=1/2,\qquad E=.15z .
\end{equation}
At this fixed threshold the supply of inner chords can run out.
We include the details of the remaining tail. For $b_*\le1/2$
the same lower-tail estimate gives integration against at most
$3z\,da/D^3$ for nonnegative increasing costs in $a=b_*-R>0$,
since $2m_c\le3v$ and $(b_*-d)/D\le1/3$. Set
\[
 A=\rho-1>0,\qquad C_1=18/D^3,\quad C_2=31C_1/2240 .
\]
For full pairing with $e=b_*-d$ we have
\[
         M-s/b_*\le \frac{C_2(4e)^4}{2b_*}uz
\]
by $2.64/4^4\le31/2240$. For $A\ge1/6$ this applies at
$b_*=1/2$ and proves \eqref{eq:threehalf}.

Let $0<A<1/6$. A supporting plane of $R+m/p$ at zero, also
evaluated at $-X$, gives a vector $l$ with
\[
 |m/p-l^\top X|\le1+A-R .
\]
Since $U(RXm)=0$ and $U(RXX^\top)=I$, squaring and integrating
against $R$ gives
\[
 |l|^2+s/(3u)\le A^2+(1-2A)z+w
               \le A^2+(1-A)z-z^2/A .
\]
For the last step use Cauchy--Schwarz with weight $1+A-R$ on
$R-1$, giving $Az-w\ge z^2/A$. Put $\xi=s/(uz)$.
Maximizing the quadratic in $z\ge0$ now yields
\[
 |l^\top X|\le L=\sqrt{10\big(A^2+A(1-A-\xi/3)_+^2/4\big)} .
\]
Indeed any standardized coordinate on the body has squared support
radius at most ten. For radius $T$ the density of its absolute value
divided by $(1-x/T)^2$ is nondecreasing by concavity of the
square root of section area. Thus its second moment is at least
$T^2/10$ by comparison with the normalized reference density.

At $b_*=1/2$ take $B=1/2+A$, $e=B/4$. The unpaired outer range
$e<a\le1/6$ contributes at most $p^2a(B+a+L)^2$ per point.
The combined bound is increasing in $a$, since $G(1)=25$.
Alternatively pair the entire range at
$b'=d+(D+A)/5$ and put $B'=4(b'-d)$. We obtain
\begin{align}
 \frac{M-2s}{uz}&\le C_2 B^4+
        C_1\int_{B/4}^{1/6} a(B+a+L)^2\,da,\label{eq:threeshort}\\
 \frac{M-2s}{uz}&\le C_2 (B')^4/(2b')+(1/b'-2)\xi .\label{eq:threeother}
\end{align}
If the left side exceeds $.30$, the second bound forces a lower
bound on $\xi$, reducing $L$ in the first. Here is the full scalar
check. Divide $[0,1/6]$ into 1024 equal intervals $[A_-,A_+]$.
With subscripts denoting evaluation at these endpoints put
\[
 Q=C_2(B'_+)^4/(2b'_-),\qquad \xi_-=(.30-Q)/(1/b'_--2).
\]
Check $Q<.30$ and use $\xi\ge\xi_-$ in the formula for $L$.
Use $A_-$ in the positive part, $A_+$ elsewhere, rounding the
square root up by $(1+\lfloor\sqrt{\lfloor 10^{16}x\rfloor}\rfloor)/10^8$
for radicand $x$. In \eqref{eq:threeshort} use $B_-$ in the lower
integration limit and $B_+$ elsewhere. The right side is less than
$.30$ throughout. The minimum margin occurs on interval 538
numbered from zero. This contradiction proves \eqref{eq:threehalf}.

\subsection*{Determinant estimates}

Let $E_*=F_3-F_2$, $s_0=1-uF_3=t-uE_*$. We have
\[
 E_*\ge1.5z(1+z),\qquad s\le s_0,\qquad t\ge1.5(1-t)z .
\]
For the first estimate write $v=z/D^2$ and $r_0=1-c$.
For the model variable $Z=(R_c-d)/D$, direct expansion of the
moments gives
\begin{align*}
 &3240P_c^4\big(\E(Z-1)^3+3v/4-v^2\big)\\
 &\qquad=c^2(13+78r_0+273r_0^2+310r_0^3+
                  165r_0^4+60r_0^5+10r_0^6).
\end{align*}
Now $E_*=2z+D^3\E(Z-1)^3$. The other estimates follow by
the matched cap comparison and $u=(1-t)/(1+z)$.

Set $B_*=\ell-t=2t-M$. By \eqref{eq:threemid},
\begin{equation}\label{eq:threeshift}
 B_*\ge (2-1/b_*)t+u(E_*-E)/b_* .
\end{equation}
For \eqref{eq:threehalf} the right side is at least $2.7(1-t)z$.
Let $B_0\ge0$ be at most the maximum of the right sides of
\eqref{eq:threeshift} for the two choices. We claim
\begin{equation}\label{eq:threealpha}
 \alpha\ge .8u^2 F_5+4u\omega^2[3s_0-2\omega(2t-B_0)],
 \qquad \omega=.36 .
\end{equation}
In \eqref{eq:trace} first use $R^3\ge3\omega^2 R-2\omega^3$
in the term with $m^2$ and apply \eqref{eq:threemid} with
the choice maximizing the lower bound in \eqref{eq:threeshift}.
Substitute $s=1-uUR^3$ and compare the expectation of
$.8R^5-4\omega^2(3-2\omega/b_*)R^3$ with its cap value. Its third
derivative is nonnegative since $4\omega^2(3-2\omega/b_*)\le8d^2$
for $b_*\le5/9$. The result gives \eqref{eq:threealpha} since
$(s_0+uE)/b_*\le2t-B_0$.

Use $K_3=183/70$, $\eta=110/219$ and put $r_*=1+2\eta$.
For $0\le F\le\min(.9,\alpha)$ take $\lambda$ as in
\eqref{eq:cond}. We have
\begin{align}
 4t^2&\le (219/70-F)W,\label{eq:threeT}\\
 P_*&\ge1+t+B_0+B_0^2+r_*t^2+
                 \tfrac12\lambda(r_*t-B_0)^2-K_3W/2 .\label{eq:threeP}
\end{align}
Indeed \eqref{eq:threeT} is \eqref{eq:trace}. We have $W\le3z$
and $W\le F_{-1}(1)-1<.3$, where the latter model bound at $c=1$
is checked below. Thus $t^2\le2.35z$ and $t<1/2$.
Use $P_*=1+\ell+(\ell^2-\tr H^2)/2$ and \eqref{eq:cond} to get
\eqref{eq:threeP} with $B_*$ in place of $B_0$, then decrease
$B_*$ to $B_0$ using $\lambda r_*t<1$.

In the plane let $Z=C^{-1/2}X$. By Theorem~\ref{th:planar-var}
we have $\Var_U(Z^\top N Z)\le2\tr N^2-.6(\tr N)^2$ for
every symmetric matrix $N$. Use $N=(J+.75jI_2)/2$, so
\[
 F_*:=\tr J^2+.75j^2=1.75j^2-2j+2-2/P_*,
 \qquad
 \tr(NJ)=2\tr N^2-.6(\tr N)^2=F_*/2 .
\]
Thus $F_*\le2z$ by Cauchy--Schwarz against $1-R$. For any
$\gamma\le1/2$ the tangent $1.75j^2\ge2\gamma j-4\gamma^2/7$
and $j=2-(2+\ell)/P_*$ give
\begin{equation}\label{eq:threereverse}
 0\ge F_*-2z\ge 2(1-\gamma)u(t+B_0)+(4\gamma-2)(1-u)
                         -4\gamma^2/7-2z .
\end{equation}
Here the coefficient of $1/P_*$ is
$2(1-\gamma)\ell+2-4\gamma\ge0$, so $1/P_*\ge u$ suffices.

For $t\le3/40$ take $\gamma=7t/4$ and $B_0=2.7(1-t)z$.
Since $z\le.73t$, the last expression in \eqref{eq:threereverse}
multiplied by $1+z$ is
\begin{align*}
 &t^2(-.25+3.5t-1.75z)+z[5.4(1-1.75t)(1-t)^2+7t-4-2z]\\
 &\qquad\ge z[2.35(-.25+2.22t)+1.4-14.71t]>0 ,
\end{align*}
a contradiction.

\subsection*{Loss in the planar variance test}

Write $j_1\ge j_2$ for the eigenvalues of $J$ and $g=j_1-j_2$.
Suppose that
\begin{equation}\label{eq:threespec}
 z\le7/80,\qquad .20\le j_0\le j\le.32,\qquad .25\le g_0\le g .
\end{equation}
Since $g^2=2F_*-2.5j^2\le4z-2.5j^2\le.25$, the matrix $N$
is positive semidefinite, with eigenvalues
$b_1=5j/8+g/4$ and $b_2=5j/8-g/4$. Put
\[
 Q(Z)=Z^\top NZ,\qquad m_0=\tr N=5j/4,\qquad V_*=\max Q/b_1 .
\]
Then $3\le V_*\le6$ by Lemma~\ref{lem:planar-marginal}. Indeed $V_*$
is at least the squared support along the top eigendirection, and
every point of the whitened base has squared norm at most six.
We use also the quantitative bound \eqref{eq:planar-deficit}
from the proof of Theorem~\ref{th:planar-var},
\[
 \Var_U Q\le 2\tr N^2-.6m_0^2-(b_1-b_2)^2(6-V_*)^2/15 .
\]
To see the correction, write $Q=(b_1-b_2)Z_1^2+b_2|Z|^2$
in the eigenbasis. The three bounds for the expansion are
$\Var_U Z_1^2\le1.4-(6-V_*)^2/15$,
$\Cov_U(Z_1^2,|Z|^2)\le.8$ and $\Var_U |Z|^2\le1.6$,
by Lemma~\ref{lem:planar-marginal} and Theorem~\ref{th:planar-mixed}. Consequently
\begin{equation}\label{eq:threefit}
 U\big([(D+m_0-Q)-(R-d)]^2\big)
 =z-2\tr(NJ)+\Var_U Q\le z-F_*/2-g_0^2(6-V_*)^2/60 .
\end{equation}

We bound this error from below on rays. Define
\[
 b_0=5j_0/8+g_0/4,\qquad
 W_0(v_1)=\tfrac53(b_0v_1-5j_0/4-D)_+ .
\]
Choose a point $Z_0$ maximizing $Q$. Use rays from $Z_0$ in
the half $Z_0^\top NZ\ge0$, and reflect the construction on the
other half. Write $Z=Z_0+y_1(Z'-Z_0)$ with $Z'$ the other
endpoint of a ray in the half. By polar integration around $Z_0$, $y_1$ has
conditional density $2y_1$ on $[0,1]$ and the angular law over rays
is weighted by the squared ray length $|Z'-Z_0|^2$. On each ray
$D+m_0-Q=A'+B'y_1-K'y_1^2$, where
$A'=D+m_0-b_1V_*$ and $K'=Q(Z'-Z_0)$. Under this
squared-ray-length-weighted angular law, the angular mean of $K'$ is
\begin{align*}
 2U[Q(Z-Z_0)\mid Z_0^\top NZ\ge0]
 &=2(m_0+b_1V_*-2U|Z_0^\top NZ|)\\
 &\le2m_0+2b_1V_*/3\le K_0:=11/5 .
\end{align*}
Indeed $Z_0^\top NZ$ has maximum $b_1 V_*$ by Cauchy--Schwarz
for the form $N$. Its absolute first moment is at least a third
of that maximum by comparison with the triangular density as in
Lemma~\ref{lem:planar-marginal}. Also $m_0\le.4$ and $b_1\le.325$.

The error in \eqref{eq:threefit} is at least $W_0(V_*)^3/165$.
To prove this, assume $W_0(V_*)>0$, set $L^2=W_0(V_*)/K_0\le1$
and note that $A'\le-.6K_0L^2$ since $V_*\ge3$.
For the density $2y_1$ take
\[
 T(y_1)=-K_0(y_1-L)(y_1-3L/5)\mathbf1_{[0,L]}(y_1).
\]
Then $\E(Ty_1)=0$, $\E T<0$, $\E(Ty_1^2)>0$ and
$\E T^2=K_0^2 L^6/75$. Along each ray $(R-d)/y_1$ is
nonincreasing by concavity and nonnegativity. Subtracting its
value at $3L/5$ against $Ty_1$ gives $\E[T(R-d)]\le0$.
After averaging over the rays the pairing with $D+m_0-Q$ is
at least the pairing with $-.6K_0L^2-K_0y_1^2$, which equals
$\E T^2$ by the zero first moment. Cauchy--Schwarz gives
the claimed bound.

It follows that $2z-F_*$ is at least twice the minimum of
$g_0^2(6-v_1)^2/60+W_0(v_1)^3/165$. Replace the second term
by its tangent at $28/5$ and minimize the resulting quadratic
over all reals. For $h_0=W_0(28/5)$ and $p_0=5b_0 h_0^2/165$,
this gives
\begin{equation}\label{eq:threegain}
 2z-F_*\ge I(j_0,g_0):=
    2(h_0^3/165+2p_0/5-15p_0^2/g_0^2).
\end{equation}

\subsection*{Rational verification in dimension three}

Start from $[0,1]\times[3/40,1/2]$ in $(c,t)$. On a closed
rectangle use subscripts $-,+$ for lower and upper bounds.
At the two endpoints in $c$ compute $P_c,m_c$, $z=F_2-1$,
$F_3,F_5$ and $E_*$ exactly. In particular $E_*$ increases
with $c$ by convexity of $x^3-x^2$ on $[d,\infty)$.
For $W_+$ bound $F_{-1}-1$ at $c_+$ by
\[
 3m_c[(1+m_c/2)\mathcal L-c]+(1-c)^2P_c/(D+P_c/3)-1 ,
 \qquad
 \mathcal L=2\left(\sum_{i=0}^{11}\frac{r^{2i+1}}{2i+1}
                   +\frac{r^{25}}{25(1-r^2)}\right),
\]
with $r=1/(1+P_c)$, rounding the result up to a multiple
of $10^{-11}$. This is the reciprocal cap bound and gives
less than $.3$ at $c=1$. Put
$u_-=(1-t_+)/(1+z_+)$ and $u_+=(1-t_-)/(1+z_-)$.
Use the following tests in order, stopping at the first acceptance.
\begin{enumerate}
\item Accept if $u_-F_{3,-}>1$ or $4t_-^2>(219/70)W_+$.
Otherwise form each of the two midpoint estimates in \eqref{eq:threeshift}
using $E_{*,-}$, taking $\delta=\min(1/3,1/(5P_{c_-}))$ and $m_{c_+}$
in $E$ for \eqref{eq:threefull}, and taking $z_+$ in \eqref{eq:threehalf}.
Minimize each midpoint estimate separately over the four endpoint pairs
$(t,u)\in\{t_-,t_+\}\times\{u_-,u_+\}$, then take $B_0$ to be the
maximum of those two minima and zero.

\item At the midpoint $t_m$ put
\[
 \gamma=\min\left(\tfrac12,\tfrac74
       \left[2-\frac{(1-t_m)(2+t_m+B_0)}{1+z_+}\right]\right).
\]
Evaluate the last expression in \eqref{eq:threereverse}
at $z_+$ and both endpoints of $t$, using $u=(1-t)/(1+z_+)$.
The smaller value $R_0$ is a lower bound on $F_*-2z$,
since the expression decreases in $z$ and is concave in $t$.
Accept if $R_0>0$.

\item Put $T_0=2+t_-+B_0$. Try this step only for
$R_0>-.005$, $z_+\le7/80$, $2-u_-T_0\le.32$ and
$u_-T_0^2\ge2$. Then $j\le2-u_-T_0$ and
\[
 g^2=(2+\ell)^2/P_*^2-4/P_*\ge(u_-T_0)^2-4u_-
\]
by monotonicity in $1/P_*\ge u_-$. Choose the largest
hundredth $g_0$ from $.25$ to $.50$ whose square is at most
this lower bound. Choose the largest hundredth $j_0$ from
$.20$ to $.28$ with
\[
 1.75j_0^2-2j_0+2-(4-2j_0)/T_0>2z_+ .
\]
Indeed $F_*$ is at least this left side with $j$ in place of
$j_0$, since $2/P_*=(4-2j)/(2+\ell)$. That function decreases
for $j\le.28$ by $T_0\ge2$. Thus $j>j_0$ and
\eqref{eq:threespec} holds if both choices exist. In that case
accept if $R_0+I(j_0,g_0)>0$ by \eqref{eq:threegain}.

\item Take the right side of \eqref{eq:threealpha} with
$F_{5,-}$, $F_{3,+}$ in $s_0=1-uF_3$, and $t_+$.
Take the minimum over $u_-,u_+$, since the quadratic is
concave or increasing for $u\ge0$. Clip the result to $[0,.9]$
for $F$. Accept if $4t_-^2>(219/70-F)W_+$.

\item Use this $F$ in $\lambda$ and put
\[
 N_0=B_0+B_0^2+r_*t_-^2+
          \tfrac12\lambda(r_*t_- -B_0)_+^2-K_3 W_+/2 .
\]
Accept if $\min((1-t_-)N_0,(1-t_+)N_0)>t_+^2+z_+$.
This gives $(1-t)P_*>1+z$ by \eqref{eq:threeP}.
\end{enumerate}
Otherwise bisect in $c$ if $c_+-c_->2(t_+-t_-)$ and in $t$
otherwise. Require both halves to pass, with no further subdivision
at depth 38 starting at zero. The five tests accept respectively
28, 3343, 1170, 159 and 2193 terminal rectangles, accounting for
all 6893, with attained outer depth 19. This proves the strict comparison in dimension three.

\section{A directional estimate for the three-dimensional base}\label{sec:axis}

Here $n=4$, $D=3/5$ and $d=2/5$. We need an upper bound on the
largest eigenvalue of $J$ that uses both the variance $z$ and the
peak $\rho=R(0)$. The observation is that the first and second powers
of $R-d$ give two different convex bodies above the same base.
Their projections bound the cost of fitting $R-d$ by a quadratic.

For a unit vector $\theta\in\R^3$ set
\[
 S=(\theta^\top C^{-1/2}X)^2,\quad V_*=\max S,\quad L=R-d,
 \qquad j_\theta=\theta^\top J\theta=D-U(LS).
\]
Thus $US=1$, $0\le L\le\rho-d$, $UL=D$ and $UL^2=D^2+z$.

\begin{lemma}\label{lem:axis}
For each row of Table~\ref{tab:axis} below take the parameters
$b,q,e_0,\beta$ as specified there. The construction below gives
numbers $g_0,g_*,g'$ independent of the body, with $g_0\le g_*$
and $g'\ge0$. Put $z_*=11/200$. Then
\[
 \lambda_{\max}(J)\le r_{\rm axis}(z,\rho):=
 \min_{\rm rows}\left\{\beta(\rho-d)+
 \begin{cases}
 g_0+(g_*-g_0)z/z_* & z\le z_*,\\
 g_*+g'(z-z_*) & z>z_* .
 \end{cases}\right\}
\]
In particular this bound is nondecreasing in both arguments.
\end{lemma}

\begin{proof}
We first work with arbitrary $b,q,\beta>0$ and $0<e\le a<q$.

\paragraph{The comparison laws.}
For $i=1,2$ form the convex body over the whitened base by
adjoining $i$ coordinates each in $[-L,L]$. Under uniform measure
its horizontal density relative to the base law is $L^i/UL^i$.
The projection in direction $\theta$ has unchanged support since
$L$ is positive in the interior. Write $E_m$ for expectation
at $S=V_* w^2$ with density $m(1-w)^{m-1}$ on $0\le w\le1$.
Under the lifted law the density of $\sqrt{S/V_*}$ relative to
this comparison with $m=3+i$ is nondecreasing. Indeed the
$(m-1)$-st root of the ordinary density is concave by
Brunn--Minkowski, so its ratio to $1-w$ is nondecreasing by
the chord inequality to the right endpoint.

Two consequences are
\begin{align}
 U(LS)&\ge \nu U[L\min(S,q)],&
 1\le\nu&\le \frac{V_*/15}{E_4\min(S,q)}, \label{eq:axisone}\\
 U[L^2\delta(S)]&\ge (D^2+z)T,&
 0\le T&\le E_5\delta(S),\qquad
 \delta(S)=\frac{(S-a)_+-(S-q)_+}{q-a}. \label{eq:axistwo}
\end{align}
For the first, take the largest allowed $\nu$. The function
$S-\nu\min(S,q)$ has $E_4$-mean zero since $E_4 S=V_*/15$.
Unless identically zero it changes sign from negative to positive.
Multiplying by the nondecreasing density ratio gives a nonnegative
integral. For the second use monotonicity of $\delta$.
Both upper limits in \eqref{eq:axisone}--\eqref{eq:axistwo} increase
weakly in $V_*$, since $\min(S,q)/V_*=\min(w^2,q/V_*)$ decreases.
For any support bracket $v_-\le V_*\le v_+$ put
\[
 s_p=\min(1,\sqrt{p/v_-}),\qquad A(s)=v_-(1-s)^6(1+6s)/21.
\]
Admissible choices are
\begin{equation}\label{eq:axistail}
 \nu=\frac1{1-(1-s_q)^5(1+5s_q)},\qquad
 T=\frac{A(s_a)-A(s_q)}{q-a}.
\end{equation}
Indeed at $V_*=v_-$ the moment $E_m(S-p)_+$ is
$2v_-(1-s_p)^{m+1}(1+(m+1)s_p)/((m+1)(m+2))$
by integrating $2v_-w(1-w)^m$ from $s_p$ to one.

On the original base $3\le V_*\le10$ by comparison of the absolute
projection with the uniform law and the law defining $E_3$.
The density is nonincreasing, and its ratio to the latter density
is nondecreasing. For $3\le v_+\le10$ choose $0\le k\le1$ with
\[
 m_0=1-k+k^2/3,\qquad v_+=m_0/(1/3-k/2+k^2/5).
\]
Existence follows by continuity. Write $E_+$ for expectation
at $S=v_+ w^2$ with density $(1-kw)^2/m_0$ on $[0,1]$.
Then $E_+S=1$ and for every convex $\psi$,
\begin{equation}\label{eq:axisconvex}
                         U\psi(S)\le E_+\psi(S).
\end{equation}
The difference of the densities of $\sqrt S$ (base minus model)
has signs minus, plus, minus, allowing empty intervals. This
follows from concavity of the first square root against the affine
second square root and $V_*\le v_+$. Equal masses and second moments
force both sign changes unless the laws agree. Subtract the secant of
$\psi$ at the squares of the two crossing points to obtain the claim.

\paragraph{Using the two lifts together.}
Apply \eqref{eq:axisone} to $j_\theta=D-U(LS)$, and split
$L^2$ into the parts weighted by $\delta$ and $1-\delta$.
By \eqref{eq:axistwo},
\begin{align*}
 j_\theta
 &\le D(1-\nu q)+\nu U[L(q-S)_+]\\
 &\le D(1-\nu q)+\frac{\nu}{2b}
       \left((D^2+z)(1-T)+U\psi(S)\right),\\
 \psi(S)&=\sup_{0\le l\le\rho-d}
             \{2b(q-S)_+l-(1-\delta(S))l^2\}.
\end{align*}
To check convexity, put $\phi(x)=x_+^2-(x-\rho+d)_+^2$.
For $S\le a$ or $S\ge q$ we have $\psi(S)=\phi(b(q-S))$.
On $[a,q]$ the maximum is
$\phi(b(q-a))(q-S)/(q-a)$, the secant between the endpoint
values. Thus $\psi$ is convex, since replacing a convex function
by its secant on one interval preserves convexity.

Apply \eqref{eq:axisconvex} before estimating this maximum.
For $i=1,2$ let $I_i(p)=E_+(p-S)_+^i$.
Set $B_0=\beta/\nu$, $\tau=B_0/I_1(e)$ and $W_0=\tau(e-S)_+$.
On $S\le a$ split off $2bW_0l$ and complete the remaining square,
giving
\[
 \psi(S)\le 2b(\rho-d)W_0+b^2(q-S-W_0)^2 .
\]
On $a<S<q$ use $\psi(S)\le b^2(q-a)(q-S)$. Since $W_0$ vanishes
there, the combined quadratic with $W_0$ omitted, divided by $b^2$,
is $(a-S)_+^2+(q-a)((q-S)_++(a-S)_+)$. Using $E_+W_0=B_0$
gives
\begin{align}
 C_0&=I_2(a)+(q-a)(I_1(q)+I_1(a))-2B_0(q-e)
                           +(\tau^2-2\tau)I_2(e),\nonumber\\
 j_\theta&\le \beta(\rho-d)+G(z),\qquad
 G(z)=D(1-\nu q)+\frac{\nu b}2 C_0+
                       \frac{\nu(1-T)}{2b}(D^2+z). \label{eq:axisG}
\end{align}
In particular the coefficient of $\rho-d$ is the same on every
support bracket, even though $\nu$ and $\tau$ can change.

\paragraph{Eliminating the support.}
\begin{table}[ht]
\centering
\small
\begin{tabular}{rrrr@{\hspace{2em}}rrrr}
$b$&$q$&$e_0$&$\beta_0$&$b$&$q$&$e_0$&$\beta_0$\\ \hline
2540&41621&15369&8860 &2388&36571&6276&2580\\
2941&36515&13147&7162 &2598&33603&4904&1816\\
3230&32498&10559&5301 &2777&31703&4454&1583\\
3373&30813&9481&4566 &2960&29991&4037&1374\\
3511&29320&8513&3929 &3144&28451&3647&1187\\
3643&27998&7636&3374 &2246&35860&1557&351\\
3766&26834&6837&2887 &2525&32564&1156&226\\
3882&25806&6105&2459 &2716&30680&1055&198\\
4090&24094&4815&1752 &&&&
\end{tabular}
\caption{Seventeen parameter choices, in two blocks. Divide every entry
by $10^4$ and set $\beta=1.03\beta_0$, $a=3q/4$.}\label{tab:axis}
\end{table}
For each choice in Table~\ref{tab:axis} use $k=i/2048$ for
$i=1,\dots,2048$ to obtain $v_+$ as above. Use the preceding value
for $v_-$, starting at three. These endpoints increase to ten,
as one checks by rational comparison. Use exact arithmetic apart
from the following outward bounds. Round square roots down by
$\lfloor\sqrt{\lfloor 10^{18}x\rfloor}\rfloor/10^9$ for radicand $x$,
or up by adding $10^{-9}$ to this lower rounding. In
\eqref{eq:axistail} round the root in $\nu$ up, and in $T$ round the
root for $s_a$ up and the one for $s_q$ down. Cap at one after
rounding, and increase a negative $T$ to zero. These choices only
decrease the unrounded upper limits on $\nu,T$.

For $p=v_+w^2$, $0\le w\le1$, integrate to obtain
\begin{align*}
 I_1(p)&=\frac{wp}{m_0}(2/3-kw/2+2k^2w^2/15),\\
 I_2(p)&=\frac{wp^2}{m_0}(8/15-kw/3+8k^2w^2/105).
\end{align*}
For $p\ge v_+$ use $I_1(p)=p-1$ and
$I_2(p)=p^2-2p+v_+^2(1/5-k/3+k^2/7)/m_0$.
For $p=a,q$ below $v_+$ round $\sqrt{p/v_+}$ up to $w$, capped at
one, and use the upper moments at $v_+w^2$. For $e$ round
$\sqrt{e_0/v_+}$ down to $w$, check $0<e=v_+w^2\le a$ and use this
$e$ exactly throughout, including in $\tau$.

For each parameter choice, take the maxima over the 2048 brackets
of $G(0)$, $G(z_*)$ and the slope of $G$ in \eqref{eq:axisG}
with these substitutions. Round each maximum up to a multiple of
$10^{-7}$ to obtain $g_0,g_*,g'$, respectively. For example the
choice starting with $3766$ gives
$-31083/5000000$, $339039/5000000$ and $112793/80000$.
Each affine function lies below the interpolation of the endpoint
bounds on $[0,z_*]$, and thereafter its slope is at most $g'$.
This proves the lemma.
\end{proof}

\section{Dimension four}\label{sec:four}

Here $D=3/5$, $d=2/5$ and $C$ is a $3\times3$ matrix.
We use two consequences of this size. The trace and determinant
of $C$ determine a quadratic relation between the traces of $J$
and $J^2$. Also, an upper bound on just the largest eigenvalue
of $J$ gives a second bound on its trace. In using the latter
we keep the peak $\rho=R(0)$ as a parameter, both in the estimate of
Lemma~\ref{lem:axis} and in the radial pairing.

\subsection*{Determinant inequalities}

Suppose $\Pi=\det C\le1/u$. Write $\tau=3+\ell$ and
$G=\ell^2-\tr H^2$. The sums of the pairwise eigenvalue products
of $C$ and $C^{-1}$ give
\[
 \Pi(3-j)=3+2\ell+G/2,\qquad
 \tau/\Pi=3-2j+(j^2-\tr J^2)/2 .
\]
Since $\tr J^2+\eta_3j^2\le K_3z$, for any $0\le\gamma\le1$
we have
\begin{equation}\label{eq:fourinv}
 6-(4-2\gamma)j-\frac{\gamma^2}{1+\eta_3}
            -2\tau/\Pi-K_3z\le0 .
\end{equation}
Indeed we used the lower tangent $2\gamma j-\gamma^2/(1+\eta_3)$
to $(1+\eta_3)j^2$. Substituting the first identity yields
\begin{equation}\label{eq:fourtan}
 u\big[6(1-\gamma)+(6-4\gamma)\ell+(2-\gamma)G\big]
 \le6(1-\gamma)+\frac{\gamma^2}{1+\eta_3}+K_3z .
\end{equation}
To see the direction, multiply \eqref{eq:fourinv} by $\Pi$ first.
The right side in \eqref{eq:fourtan} is positive and $u\Pi\le1$.

Alternatively let $0<r_0<1$ bound the largest eigenvalue of $J$ from
above, and write $B_0=1/(1-r_0)$. Then $C\preceq B_0 I$ and
\[
 0\le\det(B_0I-C)=B_0^3-B_0^2\tau+B_0\Pi(3-j)-\Pi .
\]
Thus $j\le2+r_0-B_0(\tau-B_0)/\Pi$. Given $\tau\ge\tau_0>0$,
$u\ge u_-$ and $z\le z_+$, set $Q_0=B_0(\tau_0-B_0)$.
Provided $(4-2\gamma)Q_0\ge2\tau_0$, we obtain
\begin{equation}\label{eq:fourshift}
 6-(4-2\gamma)(2+r_0-u_-Q_0)
 -\frac{\gamma^2}{1+\eta_3}-2u_-\tau_0-K_3 z_+\le0 .
\end{equation}
Indeed after substitution into \eqref{eq:fourinv} the numerator
multiplying $1/\Pi$ is increasing in $\tau$ and nonnegative
at $\tau_0$.

There is also a direct product estimate. If $\rho\le\rho_+$ then
$I=U(RXX^\top)\preceq\rho_+ C$. With $a_0=1/\rho_+$ this gives
\begin{equation}\label{eq:fourcorners}
 1\ge u\Pi\ge u a_0 B_0(\tau-a_0-B_0).
\end{equation}
In fact $\Pi-a_0 B_0(\tau-a_0-B_0)$ is affine in each
eigenvalue of $C$ separately.
The difference vanishes at mixed corners of $[a_0,B_0]^3$ and is
$a_0(B_0-a_0)^2$ or $B_0(B_0-a_0)^2$ at the two remaining corners.

\subsection*{Pairing at a prescribed peak}

Fix $\rho\in[\rho_-,\rho_+]$, $\rho_-\ge1$. Take
\[
 \delta=\min(11/40,(\rho_--d)/(6D)),\qquad b_*=d+D\delta .
\]
Then $\rho-b_*\ge5D\delta$ and $b_*^2\le2d^2$.
Use the nonlinear pairing with these parameters. Its cost divided by
$p^2(D\delta)^3$, on $f<\delta$, is bounded by the increasing
function
\[
 \Phi(q)=q(5+q)^2\frac{1-\sigma}{1+\sigma+\sigma^2+\sigma^3},
 \qquad q=1-f/\delta=1-\frac{6\sigma^5}{\sum_{i=0}^5\sigma^i}.
\]
Since $\delta\le1/3$, the lower-tail comparison allows us to
integrate this bound against $3m_c(1-m_cf)^2\,df$.
Changing variables to $q$ gives
\begin{align}
 b_* M&\le s+uE_*,\nonumber\\
 E_*&=9m_cD^3\delta^4\int_0^1\Phi(q)
              \big(1-m_c\delta(1-q)\big)^2\,dq .\label{eq:fourrad}
\end{align}
For an upper bound on the integral take
$I_0+I_1m_c\delta+I_2(m_c\delta)^2$, with
\[
 I_0=\frac{17593474747593}{6250000000000},\quad
 I_1=-\frac{9803312712597}{10^{13}},\quad
 I_2=\frac{812741225539}{5\cdot10^{12}} .
\]
To obtain these numbers, use the 8192 equal intervals in $\sigma$
between zero and one. On each resulting interval $[q_1,q_2]$ in
increasing order of $q$, use the constant $\Phi(q_2)$.
For $i=0,1,2$ round each contribution
\[
 (-1)^i\binom2i\Phi(q_2)
 \frac{(1-q_1)^{i+1}-(1-q_2)^{i+1}}{i+1}
\]
up to a multiple of $10^{-14}$ and sum to obtain $I_i$. This first
majorizes $\Phi$ against a nonnegative weight, then rounds the signed
coefficients upwards.

For $F_i=\E R_c^i$, equations \eqref{eq:basic}, \eqref{eq:ell}
and the cap comparison now give
\begin{align}
 \ell &\ge (3-1/b_*)t+u(F_3-F_2-E_*)/b_*,\label{eq:fourline}\\
 \alpha &\ge 4ub_*^2+u^2\big[.8 F_5-4b_*^2(F_3+2E_*)\big].
 \label{eq:fourfloor}
\end{align}
For the first use $s\le t-u(F_3-F_2)$. For the second use
$R^3\ge3b_*^2R-2b_*^3$ and \eqref{eq:fourrad} in \eqref{eq:trace},
then compare $.8R^5-4b_*^2R^3$ with the cap as before.

\subsection*{Additional tests on a rectangle}

Apply the primary test first, with the pairing choice for $n=4$.
For a rectangle not yet accepted, try the following tests if
$c_+-c_-\le1/32$ and $y_+-y_-\le1/8$. Here $\lceil\cdot\rceil_i$
and $\lfloor\cdot\rfloor_i$ round up and down to multiples of $10^{-i}$.
Let $p_*$ be the primary lower bound on $1/P_c$. Use the original
$y$ endpoints and the primary moment bounds $v_\pm,x_\pm$,
$F_{3,\pm},F_{5,-},W_+$, where $W_+$ bounds $W$ using the
reciprocal series at $c_+$. Set $z_\pm=D^2v_\pm$ and
\[
 t_-=\max(0,x_- y_-(1+z_-)-z_+),\qquad
 t_+=\min(1,x_+ y_+(1+z_+)-z_-).
\]
Indeed $t=xy(1+z)-z$. Accept if $t_->t_+$ or
$4t_-^2>4(K_4-4\mu)W_+$ by \eqref{eq:full}.
If $t_+=1$, subdivide. Otherwise use
$u_-=(1-t_+)/(1+z_+)$ and $u_+=(1-t_-)/(1+z_-)$ throughout the
additional tests.

On a peak interval $[\rho_-,\rho_+]$ take $\delta,b_*$ as
in \eqref{eq:fourrad}. Use $m_-=\lfloor m_{c_-}\rfloor_{11}$
and $m_+=\lceil m_{c_+}\rceil_{11}$ to form
\[
 E_+=\left\lceil9m_+D^3\delta^4
 [I_0+I_1m_-\delta+I_2(m_+\delta)^2]\right\rceil_{11}.
\]
Use $A_-=F_{3,-}-1-D^2\lceil v(c_-)\rceil_{10}$
as a lower bound on $F_3-F_2$, with $v(c_-)$ the model variance
of the mean-one cap at the left endpoint. Indeed the function
$w_1\mapsto w_1^3-w_1^2$ is convex on
$[d,\infty)$, so its model mean increases with $c$. Put
\[
 A=\left\lfloor\min_{z'\in\{z_-,z_+\}}
           \frac{A_--E_+}{b_*(1+z')}\right\rfloor_{11},
 \qquad \ell_0(t)=(3-1/b_*-A)t+A .
\]
Then $\ell\ge\ell_0(t)$ by \eqref{eq:fourline} and $u=(1-t)/(1+z)$.
Require nonnegative slope and intercept to use the interval.
Write $e=\ell_0(t_-)$ and accept the interval if $e>3t_+$
since $\ell=3t-M\le3t$.

Use \eqref{eq:fourfloor} with $F_{5,-}, F_{3,+}, E_+$ and take
the minimum over $u_-,u_+$, denoting it by $F_{\rm raw}$. The
quadratic is concave or increasing on the nonnegative axis.
Put $F=\min(1.5,\max(0,\lfloor F_{\rm raw}\rfloor_{11}))$,
check $N_0=K_4-(1+\eta)F>0$, and use $\lambda=F/N_0$.
Accept the interval if $4t_-^2>[4(K_4-4\mu)-F]W_+$ by
\eqref{eq:trace}.

\paragraph{Eigenvalue test.}
Take $r_0=\min(D,x_+\operatorname{up}(13/7))$, with
$\operatorname{up}$ the upper square root from the primary test.
Indeed $I=U(RXX^\top)\succeq d C$ and the fourth moment bound on
the whitened base gives $|q|\le x\sqrt{13/7}$ for each eigenvalue
$q$ of $J$. If $\rho_+<2$, try also the smaller of this $r_0$ and
$\lceil r_{\rm axis}(z_+,\rho_+)\rceil_{11}$ by Lemma~\ref{lem:axis}.
For each positive choice put $\tau_0=3+e$, form $B_0,Q_0$ as in
\eqref{eq:fourshift} and if $2Q_0\ge\tau_0$ set
\[
 \gamma=\max\big(0,\min(1,2-\tau_0/Q_0,
             (1+\eta_3)(2+r_0-u_-Q_0))\big).
\]
Accept if \eqref{eq:fourshift} fails. If $\rho_+<2$, using the smaller
$r_0$, also accept if $u_- a_0 B_0(\tau_0-a_0-B_0)>1$ by
\eqref{eq:fourcorners}, independently of the restriction on $Q_0$.

\paragraph{Supporting plane test.}
By \eqref{eq:cond}, $G\ge g(\ell,t)$ with
\[
 g(\ell,t)= (2+\lambda)\ell^2-4B_1t\ell+
           4(1+\eta)B_1t^2-K_4W_+,\qquad B_1=1+(1+\eta)\lambda .
\]
This is convex, since its quadratic part is
$\ell^2+(2t-\ell)^2+4\eta t^2+\lambda(\ell-2(1+\eta)t)^2$.
Take its tangent plane at
\[
 t_c=(t_-+t_+)/2,\qquad
 \ell_c=\max(\ell_0(t_c),2B_1t_c/(2+\lambda)).
\]
The plane has nonnegative coefficient of $\ell$, so evaluating
it at $(\ell_0(t),t)$ gives an affine lower bound $G_0(t)$.
Use
\begin{align*}
 \gamma&=\max\left(0,\min\left(1,(1+\eta_3)
 \left[3-\frac{1-t_c}{1+z_+}\big(3+2\ell_0(t_c)+G_0(t_c)/2\big)
 \right]\right)\right),\\
 L(t)&=(6-4\gamma)\ell_0(t)+(2-\gamma)G_0(t).
\end{align*}
With $\beta$ the slope of $L$, accept if at both endpoints of $t$
\begin{multline}\label{eq:fourend}
 (1-t)L(t)-6(1-\gamma)(t+z_+)
 -(1+z_+)\big[\gamma^2/(1+\eta_3)+K_3 z_+\big]\\
 >(-\beta)_+(t_+-t_-)^2/4 .
\end{multline}
Indeed multiply \eqref{eq:fourtan} by $1+z$ and use $u(1+z)=1-t$.
Replacing $z$ by $z_+$ in the resulting difference only decreases it.
The left side of \eqref{eq:fourend} has quadratic coefficient
$-\beta$, so the right side bounds its possible dip below the
secant. Thus acceptance contradicts \eqref{eq:fourtan}.

\paragraph{Subdivision.}
The cap comparison and $f(0)\le4$ put $\rho$ in
$[d+Dp_*,d+4D]$. Try this whole interval first. If it fails
and $1.39$ (where the bound $(\rho_--d)/(6D)$ on the radial
parameter $\delta$ reaches $11/40$) is interior, split there and
test the upper part as a single interval. On the lower part, start at depth zero and
bisect each unaccepted interval up to depth 14. Each split requires
success on both halves. If any required interval fails, or the
initial interval failed with no interior split at $1.39$, return
to subdivision in $c,y$.

Start at $[0,1]\times[0,12]$. If neither the primary test nor the
additional tests accept a rectangle, bisect in $c$
if $2(c_+-c_-)\ge y_+-y_-$ and in $y$ otherwise. A remaining
unaccepted rectangle at depth 42 would give no conclusion.
With the primary test and peak tests just described all
$41\,878$ terminal rectangles pass, with attained outer depth 26. This proves the strict
comparison in dimension four.

\appendix
\section{Sharp variance of quadratic forms on symmetric planar convex bodies}\label{app:planar}

This appendix is self-contained and proves Theorems~\ref{th:planar-var} and~\ref{th:planar-mixed},
together with Lemma~\ref{lem:planar-marginal} and the retained support-deficit estimate
\eqref{eq:planar-deficit} used in Section~\ref{sec:three}. All notation below is local to
this appendix. Throughout, $Z$ denotes a uniform point of an origin-symmetric compact convex
set $K_0\subset\R^2$ with interior, in the normalization $\E[ZZ^\top]=I_2$, and $Q_0=|Z|^2$.
The uniform law and symmetry assumptions are part of both theorems, and the argument uses no
high-dimensional variance estimate. Before whitening, the extremizing square corresponds to a
parallelogram, with the diagonal alignment condition imposed after transforming both the body
and the quadratic form.

\subsection{From the mixed moment to the variance}

\begin{lemma}\label{lem:planar-marginal}
For any unit coordinate $X$ of $Z$ and $T_0=\max_{K_0} X$ one has
$3\le T_0^2\le6$ and
\[
 \frac95\le \E X^4\le\frac{12}5-\frac{(6-T_0^2)^2}{15}.
\]
If $\E X^4=12/5$ then $K_0$ is a square with a diagonal in the
$X$ direction.
\end{lemma}
\begin{proof}
The density of $|X|$ on $[0,T_0]$ is nonincreasing and concave by
symmetry and concavity of section lengths. Its ratio to $T_0-x$ is
nondecreasing by the chord inequality to the right endpoint.
It is therefore between the triangular and uniform laws on $[0,T_0]$
in stochastic order, by single crossings. Their second moments are
$T_0^2/6$ and $T_0^2/3$, giving the support bounds.

Compare first with the uniform law on $[0,\sqrt3]$. By monotonicity,
the density difference (actual minus reference) has successive signs
$+,-,+$, allowing empty parts. The masses and second moments agree,
so unless there is equality of laws both changes of sign occur.
For crossing points $a,b$, integrate the density difference against
$(x^2-a^2)(x^2-b^2)$. This gives the lower bound.

For the upper bound use a nonnegative affine density on $[0,T_0]$
with second moment one, possible by interpolating the triangular
and uniform densities. By concavity the signs are now $-,+,-$,
so the same argument bounds the fourth moment by that of the affine
density. Integration of $x^4$ against the latter gives
$4T_0^2/5-T_0^4/15$. Equality at $12/5$ forces $T_0^2=6$ and the
triangular law. In this case the upper and lower graphs of $K_0$
over the $X$ coordinate are affine on each side of zero since their
difference is affine there and one graph is concave while the other is convex.
The body is a parallelogram with vertices at the two extremes and
the two ends of the central section. Identity covariance makes
a parallelogram a square, by writing it as a linear image of
$[-\sqrt3,\sqrt3]^2$. The extreme vertices lie on the required axis
by orthogonality of the diagonals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:planar-var} from Theorem~\ref{th:planar-mixed}]
Use coordinates $(X,Y)$ in an orthonormal eigenbasis of $N$.
By changing the sign of $N$ and relabeling we may take the
eigenvalues $b,a$ to satisfy $b\ge a$ and $b\ge0$.
Theorem~\ref{th:planar-mixed} gives
$\Cov(X^2,Q_0)\le4/5$ and by summation $\Var Q_0\le8/5$.
For $b\ge a\ge0$, write $\delta_X=(6-(\max_{K_0} X)^2)^2/15$ and use
Lemma~\ref{lem:planar-marginal}. Then
\begin{align}
 \Var((b-a)X^2+aQ_0)
 &\le (b-a)^2(7/5-\delta_X)+\tfrac85 a(b-a)+\tfrac85 a^2\nonumber\\
 &=\tfrac75(b^2+a^2)-\tfrac65ab-(b-a)^2\delta_X .\label{eq:planar-deficit}
\end{align}
For $b\ge0\ge a$, apply the lower fourth moment bound to
$(X\pm Y)/\sqrt2$ and average to get
\[
 \E X^2Y^2\ge \tfrac25+\tfrac16(\delta_X+\delta_Y).
\]
Consequently
\[
 \Var(bX^2+aY^2)
 \le \tfrac75(b^2+a^2)-\tfrac65ab
 -(b^2-ab/3)\delta_X-(a^2-ab/3)\delta_Y .
\]
Dropping the deficits gives the asserted bound in both cases.
For nonzero scalar matrices equality requires a square by
Theorem~\ref{th:planar-mixed}. For distinct eigenvalues equality forces
one of the coordinates to have fourth moment $12/5$, so the
diagonal condition follows by the lemma. Conversely in diagonal
coordinates on a square the fourth moments are $12/5$ and
$\E X^2Y^2=2/5$, giving equality.
\end{proof}

\subsection{The boundary as a mixture}

Fix the direction $u$ in Theorem~\ref{th:planar-mixed}. Choose linear
coordinates $(x,y)$ with $x$ a positive multiple of $u^\top Z$
of range $[-1,1]$. Shear $y$ by a multiple of $x$ so the two extreme
vertical chords have midpoint zero. By symmetry one shear suffices.
Our body is now
\[
   -1\le x\le1,\qquad -g(-x)\le y\le g(x),
\]
where $g$ is concave, nonnegative and continuous, including at the
endpoints by convexity and compactness. Write $\Sigma$ for the covariance
in these coordinates. Then the desired mixed moment is
\begin{equation}\label{eq:planar-invariant}
  \frac{\E[x^2 (x,y)\Sigma^{-1}(x,y)^\top]}{\E x^2}.
\end{equation}
Indeed the quadratic factor is the squared norm in the original
identity covariance position.

For $i\ge0$ and $j\ge1$ integers define
\[
 M_{i,j}=\frac1j\int_{-1}^1 x^i g(x)^j\,dx.
\]
Whenever $i+j$ is odd this is half the integral of $x^i y^{j-1}$
over the body by reflection. Set
\[
 \begin{array}{c|rrrrrrr}
      &\mathsf{D}&\mathsf{E}&\mathsf{F}&\mathsf{G}&\mathsf{H}&\mathsf{I}&\mathsf{J}\\ \hline
 (i,j)&(0,1)&(2,1)&(4,1)&(1,2)&(3,2)&(0,3)&(2,3).
 \end{array}
\]
Thus $\mathsf{D}$ is half the area, and $\Sigma=\mathsf{D}^{-1}\left(\begin{smallmatrix}
 \mathsf{E}&\mathsf{G}\\\mathsf{G}&\mathsf{I}\end{smallmatrix}\right)$. Direct substitution in
\eqref{eq:planar-invariant} gives
\[
 \frac{\mathsf{D}(\mathsf{F}\mathsf{I}-2\mathsf{G}\mathsf{H}+\mathsf{E}\mathsf{J})}{\mathsf{E}(\mathsf{E}\mathsf{I}-\mathsf{G}^2)} .
\]
The denominator is positive. Our task is therefore to prove
\begin{equation}\label{eq:planar-gap}
 \mathcal P(g)=14\mathsf{E}(\mathsf{E}\mathsf{I}-\mathsf{G}^2)-5\mathsf{D}(\mathsf{F}\mathsf{I}-2\mathsf{G}\mathsf{H}+\mathsf{E}\mathsf{J})\ge0.
\end{equation}

For $-1<s<1$ let
\[
 G_s(x)=\min\left(\frac{1+x}{1+s},\frac{1-x}{1-s}\right).
\]
These tents of height one have integral one. Include
$G_{-1}(x)=(1-x)/2$, $G_1(x)=(1+x)/2$.
There is a positive finite measure $\nu$ on $[-1,1]$ such that
\begin{equation}\label{eq:planar-mixture}
       g(x)=\int G_s(x)\,d\nu(s)\qquad (-1<x<1).
\end{equation}
Indeed a piecewise linear concave graph has this form. Take the
two endpoint values as the endpoint masses, and at each interior
knot take the drop in slope multiplied by $(1-s^2)/2$. The resulting
sum has the given endpoint values and all the same slope drops.
Approximate $g$ uniformly by piecewise linear interpolants. The total
masses converge to $\int g$, so a subsequence converges weakly as
measures on the compact interval. At each interior $x$ the integrand
is continuous in $s$, proving \eqref{eq:planar-mixture}.

The polynomial $\mathcal P$ has degree five in the graph. Let
$\mathcal B(g_1,\ldots,g_5)$ be its symmetric multilinear polarization,
normalized by $\mathcal B(g,\ldots,g)=\mathcal P(g)$.
In each product of three moments in \eqref{eq:planar-gap}, distribute the
five inputs over the five occurrences of $g$ in the three integrals
and average over all $5!$ assignments. Fubini's theorem gives
\[
 \mathcal P(g)=\int\mathcal B(G_{s_1},\ldots,G_{s_5})\,
                  d\nu(s_1)\cdots d\nu(s_5).
\]
The integrand is continuous in the five knots even at the endpoints,
by dominated convergence. Thus it suffices for the sign to prove
nonnegativity on ordered interior knots.

\subsection{Four nonnegative expansions}\label{sec:planar-check}

Introduce six nonnegative gap variables $d_0,\ldots,d_5$. Put
\[
 L_0=\sum_{i=0}^5 d_i,\qquad x_0=-L_0,\qquad x_{i+1}=x_i+2d_i
 \quad (0\le i\le5).
\]
Then $x_6=L_0$. For $k=1,\ldots,5$ use the unnormalized tents
\[
 T_k(x)=
 \begin{cases}
   (L_0-x_k)(L_0+x),&x\le x_k,\\
   (L_0+x_k)(L_0-x),&x\ge x_k .
 \end{cases}
\]
For interior knots $T_k(x)=(L_0^2-x_k^2)G_{x_k/L_0}(x/L_0)$.
Every ordered five-tuple occurs by taking $L_0=1$. Replacing the tents
by these positive multiples preserves the sign by multilinearity.
We use the integrals on $[-L_0,L_0]$ in the calculation below.

Here are full integer arithmetic instructions for the expansion.
For an ordered block $W$ of $j$ different indices define the
polynomial
\[
 \mathsf{U}_i(W)=\frac{360}{j}\int_{-L_0}^{L_0}x^i\prod_{k\in W}T_k(x)\,dx.
\]
For triples of exponents and block lengths put
\[
 \mathsf{A}(i_1,i_2,i_3\,|\,j_1,j_2,j_3)=
  \sum_{\pi\in S_5}\mathsf{U}_{i_1}(W_1)\mathsf{U}_{i_2}(W_2)\mathsf{U}_{i_3}(W_3),
\]
where the three consecutive blocks of $\pi$ have lengths $j_1,j_2,j_3$.
Form
\begin{align*}
 \mathsf{P}={}&14[\mathsf{A}(2,2,0\,|\,1,1,3)-\mathsf{A}(2,1,1\,|\,1,2,2)]\\
     &-5[\mathsf{A}(0,4,0\,|\,1,1,3)-2\mathsf{A}(0,1,3\,|\,1,2,2)+\mathsf{A}(0,2,2\,|\,1,1,3)].
\end{align*}
At $L_0=1$ this is $120\cdot360^3$ times the desired polarization
on the unnormalized tents. Every term has degree 17 in the six gaps
since $\mathsf{U}_i(W)$ has degree $i+2j+1$.

For precision, the following recurrence computes each $\mathsf{U}_i(W)$ with
integer coefficients. Start it at zero. For each segment
$[x_r,x_{r+1}]$, $0\le r\le5$, use the $m=i+j$ linear factors on it,
namely $i$ copies of $x$ and the $j$ tents. At knot endpoints either
formula for the value of a tent at its own knot agrees. Initialize
$a_0=1$, regarding other entries as zero. For every factor with
left and right endpoint values $v,w$, simultaneously replace
$a_k$ by $v a_k+w a_{k-1}$, increasing the array length by one.
Add to $\mathsf{U}_i(W)$ the polynomial
\[
  2d_r\sum_{k=0}^m\frac{360\, a_k}{j(m+1)\binom mk}.
\]
Indeed the array gives the coefficients in the basis
$t^k(1-t)^{m-k}$ on this interval, and integrating each basis
element gives $1/((m+1)\binom mk)$. All displayed divisors divide
360 for the seven moments used here.

Let $S_{ij}$ act on a polynomial by substituting $d_i+d_j$ for
$d_i$, leaving all other variables unchanged. It parametrizes
the region where the original $d_i\ge d_j$ by nonnegative variables.
For a monomial with exponent $k$ at $i$, move $r$ units of this
exponent to $j$ for each $0\le r\le k$, multiplying the coefficient
by $\binom kr$ and summing contributions to equal monomials.
The following table gives the complete sign check, counting only
nonzero coefficients after collection. Operations act from right
to left.
\begin{center}
\begin{tabular}{lrr}
Polynomial & Nonzero & Negative\\ \hline
$\mathsf{P}$ & 13016 & 94\\
$S_{05}\mathsf{P}$, $S_{50}\mathsf{P}$ & 17454 each & 24 each\\
$S_{04}S_{05}\mathsf{P}$, $S_{51}S_{50}\mathsf{P}$ & 18383 each & 0\\
$S_{40}S_{05}\mathsf{P}$, $S_{15}S_{50}\mathsf{P}$ & 18437 each & 0
\end{tabular}
\end{center}
In each last expansion the smallest positive coefficient is
$106168320000$. As a further arithmetic check, the sums of
coefficients of the two types in the last two rows, respectively, are
\[
 9501127967024087040000,\qquad 10711318823253835776000.
\]
Thus $\mathsf{P}$ is nonnegative everywhere on the nonnegative orthant.
Indeed first compare $d_0,d_5$. On the first half compare their
difference $d_0-d_5$ with $d_4$, and on the other half compare
$d_5-d_0$ with $d_1$. These four closed regions cover the orthant,
including ties and zero gaps. This proves \eqref{eq:planar-gap}.

\subsection{Rigidity}

The nonnegative polarization has a simple strictness test with four
inputs equal. For $-1\le s<t<1$,
\begin{align}
 5\mathcal B(G_s,G_s,G_s,G_s,G_t)
 &=\left.\frac{d}{d\epsilon}\mathcal P(G_s+\epsilon G_t)
          \right|_{\epsilon=0}\nonumber\\
 &=\frac{(t-s)^2(1-t)(s^2+6st-6s+12t^2+6t+1)}
              {108(1-s)^2(1+t)}>0 .\label{eq:planar-strict}
\end{align}
For clarity, this identity follows by using
\[
 (\mathsf{D},\mathsf{E},\mathsf{F},\mathsf{G},\mathsf{H},\mathsf{I},\mathsf{J})=
 \left(1,\frac{1+s^2}6,\frac{1+s^2+s^4}{15},\frac{s}6,
 \frac{s(2s^2+1)}{30},\frac16,\frac{6s^2+1}{90}\right)
\]
at $G_s$. For the derivative replace each moment in turn by
$\int_{-1}^1 x^i G_s^{j-1}G_t\,dx$ and sum by the product rule.
Explicitly, with $B_{k,l}(a,b)=\int_a^b x^i(1+x)^k(1-x)^l\,dx$,
the replacement is
\[
 \frac{B_{j,0}(-1,s)}{(1+s)^{j-1}(1+t)}
 +\frac{B_{1,j-1}(s,t)}{(1-s)^{j-1}(1+t)}
 +\frac{B_{0,j}(t,1)}{(1-s)^{j-1}(1-t)} .
\]
Expanding the binomials gives \eqref{eq:planar-strict}, with $s=-1$
by continuity. For $t\le3/4$ the quadratic factor in the numerator
is decreasing in $s\le t$ and at least $1+19t^2$. For $t>3/4$
it is at least its unconstrained minimum $3t^2+24t-8>0$.

If the support of $\nu$ contains an interior point and another
distinct point, take the interior point as the single perturbing
knot $t$ and the other point as $s$. If necessary reflect the
horizontal coordinate first. This preserves \eqref{eq:planar-gap}, since
both $\mathsf{G}$ and $\mathsf{H}$ change sign together. By continuity the polarization
is positive in a neighborhood of the resulting tuple of support
points, so the integrated gap is strictly positive. The choice of
the single knot matters, since the derivative may vanish for $t=1$.

Equality therefore leaves only a single interior tent or a measure
supported on the two endpoints. A single tent gives a parallelogram
with opposite vertices at the graph peaks and at the endpoints of
the horizontal interval. An affine upper graph from endpoint tents
gives a parallelogram as well. In the original normalization this
means a square. Conversely, in side coordinates on
$[-\sqrt3,\sqrt3]^2$ the components are independent with second
moment one and fourth moment $9/5$. Sign symmetry kills the off-diagonal
entry of $\E[ZZ^\top Q_0]$, and both diagonal entries are $14/5$.
This proves Theorem~\ref{th:planar-mixed} and completes the argument.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}